\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.95in,centering,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{microtype}

\newcommand{\prc}{\mathfrak p}

\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Yuto Manaka},pdftitle={What a single minimax risk reveals about a sequential experiment}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\cP}{\mathcal P}

\newcommand{\ind}{\mathbf 1}
\newcommand{\ep}{\varepsilon}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\dec}{\mathrm{dec}}
\newcommand{\Dplus}{D_{+}}
\newcommand{\M}{\mathcal N}
\newcommand{\va}{\operatorname{Var}}
\newcommand{\Be}{\operatorname{Beta}}
\newcommand{\ess}{\operatorname*{ess\,inf}}
\newcommand{\dd}{\,d}
\newcommand{\bd}{\overline}
\newcommand{\tv}{\mathrm{TV}}
\title[What a single minimax risk reveals]{What a single minimax risk reveals\\ about a sequential experiment}
\author{Yuto Manaka}
\date{}
\begin{document}
\lefthyphenmin=3
\righthyphenmin=3
\begin{abstract}
What can near-optimal estimation of a single event probability tell us
about the entire record of a sequential experiment?

We consider independent and identically distributed observations under
a uniform bound $B$ on the expected sample size. Under a mixture
condition, we show that minimax optimality under squared loss uniquely
determines the sample-size distribution. The optimal law is supported
on $\{\lfloor B\rfloor,\lceil B\rceil\}$ and has mean $B$.

For the model of all probability laws, or of all laws absolutely
continuous with respect to a fixed probability measure, we establish
a quantitative recovery theorem for every nontrivial event. If the minimax risk of a design
exceeds the optimum by $\varepsilon$, its stopped record can be used
to simulate exactly the entire sample of the optimal independent-length
experiment with probability at least $1-K_B\varepsilon$, uniformly
over the model. The original experiment can itself be reconstructed
from the successful and unsuccessful branches together.

We determine the largest reversible fraction for every design and
the sharp linear bounds for both forms of recovery when $0<B\le2$.

We further identify an exact threshold. The sharp coefficient for
one-way recovery is independent of the observation space if and only if $0<B\le2$.
\end{abstract}
\maketitle
\section{Introduction}\label{intro}

An inspector measures the breaking strength of each specimen and
records whether it meets a standard. The decision to test another
specimen may depend on the precise strengths observed so far. Yet
the inspector is judged solely on the accuracy of an estimate of the
failure rate. If that estimate is nearly optimal, what can a second
investigator do with the strength measurements?

Suppose the second investigator had planned to choose the sample size
independently of the measurements, using the optimal plan described
below. Can the inspector's record be used to
reproduce the joint law of the sample size and all the measurements,
in order, under this plan? The difficulty is that the decision to
stop may itself reveal something about the measurements. Conditional
on the number of tests, the observations need no longer form an
independent sample from the population.

We show that, in the two full models defined below, the probability of failure
in recovering the optimal reference sample is at most a constant
times the excess risk for estimating the failure rate. A single randomized procedure
works for every population. It reports success with the same
probability under each population law and, conditional on success,
produces exactly the law of the reference sample. We call this
\emph{extraction}. In a second version, \emph{decomposition}, the
two branches together must also permit simulation of the original
experiment. Both requirements concern distributions. Neither calls
for identifying the particular values that an unperformed test
would have produced.

\goodbreak
For example, with a budget of $B=3/2$ observations on average, the
optimal reference plan flips a fair coin to choose between one test
and two. The sharp multipliers of the excess risk are
$419.819873\ldots$ for extraction and $839.639746\ldots$ for
decomposition (Example~\ref{numbers}). Thus an excess of at most
$10^{-4}$ guarantees success probabilities of at least $0.9580$ and
$0.9160$, respectively. This guarantee requires a bound on the
worst-case mean squared error over the model. A single realized
estimation error cannot supply it.

Does the detail recorded by the instrument matter? At $B=3$,
compare a device
that reports only pass or fail with one that also distinguishes
four ranges of breaking strength below the standard. In the
corresponding full models the optimal risk is the same, yet the
sharp multiplier for extraction increases by a factor of $3/2$.
A stopping rule can use the extra detail to make particular
combinations of measurements scarce. To reproduce the full sample
one must account for precisely those combinations. Theorem~\ref{allsep}
locates the boundary exactly. The sharp extraction coefficient is
universal through budget two. At every larger budget, sufficiently
detailed observations make extraction strictly more costly than in
the binary model.

\subsection{Outline}
The proof proceeds from the risk to the length of the record and
from its length to its contents. After the main results in
Section~\ref{model}, a tilted beta prior quantifies the cost of
stopping early or late (Section~\ref{bayes}). A polynomial determined
by the first few continuation decisions turns this average cost into
a uniform bound (Section~\ref{uniform}). In Section~\ref{recovery}
we symmetrize the record and use polarization to pass from repeated
copies of a single law to products of different laws. Reversing the
symmetrization then yields the recovery procedure.

Sections~\ref{one}--\ref{perturb} give the sharp bounds through
budget two. Section~\ref{truncate} reduces the horizon and studies
when a finite alphabet suffices. Sections~\ref{sharpExt}
and~\ref{spectral} compare designs that use the measurements with
those that use only their binary marks. Section~\ref{third} states
the sharp formulas for $2<B<3$. Sections~\ref{gen}--\ref{proofrich}
prove them, and Section~\ref{separate} completes the comparison
for every budget. Sections~\ref{limits} and~\ref{dom} examine what
remains true in restricted models. Appendix~\ref{poly} proves the
polynomial inequality, and Appendix~\ref{lpsec} gives linear programs
with explicit error bounds.

\subsection{Relation to earlier work}
The minimax estimator of a binomial proportion under squared loss
is classical \cite{HL50}. Hodges and Lehmann
\cite[Problem~5 and Section~3]{HL51} also prove that sequential
Bernoulli sampling cannot improve on the fixed-size minimax value
when the expected sample size is uniformly bounded by that same
integer. A truncation argument removes the fixed horizon. We take
this value as the benchmark at integer budgets.

For random sample sizes, He \cite{He} shows that substituting an
ancillary sample size into the fixed-size minimax rule for a
multinomial problem can destroy minimaxity. Amrhein \cite{Amrhein}
studies the hypergeometric case. Jokiel-Rokita
\cite[Theorem~1]{JR} considers prediction with a known sample-size
law. For a binomial proportion, dividing the future count by the
future sample size and letting that size tend to infinity removes
the future-sample variance term from her equation. In the regime
with a positive root, the result is \eqref{root}. Medin et al.\
\cite{Medin} design randomized stopping rules for Bernoulli estimation
under a prior-averaged budget and discuss a minimax analogue. Here
we optimize over stopping rules that may inspect the full observations
and must satisfy the budget under every law.

Our notion of recovery uses Blackwell's comparison of experiments
by randomization \cite{Blackwell}. Bahadur \cite{Bahadur} develops
sufficiency for sequential decision problems. Greenshtein \cite{G96}
studies zero deficiency for sequential experiments. Greenshtein and
Torgersen \cite{GT97,GT98} derive necessary comparisons of sample
sizes from information orderings under equivalence of the
single-observation laws or under exponential family assumptions.
Our question runs in the other direction. Starting from near-optimal
performance for one functional under one loss, we construct a common
simulation and bound its probability of exact success. Whether the
length law alone suffices for recovery depends on the model.

Two analytic ingredients link these questions. The passage from
diagonal product integrals to a symmetric function is related to
completeness of order statistics \cite[Theorem~1 and Remark~1]{Mattner}.
We use a quantitative form of polarization \cite{Thomas}. Our
inequality for nonnegative polynomials has an analogue on spheres
\cite[Proposition~5.2]{DGT}. For integral $d=c+2$, normalization to
probability measure gives the same constant. For the interval version,
Dai, Gorbachev and Tikhonov refer to Levenshtein \cite{Lev}. We give
a direct proof for the real parameters arising from \eqref{root}.

Finally, approximate simulation arises in the study of Poissonization
\cite{LZ} and sample amplification \cite{AGHSV}. If extraction fails
with probability $t$, returning a fixed record on failure gives a
total variation error of at most $t$, with total variation defined
as the supremum over events. Even when reverse simulation is exact,
a small total variation error need not give any positive probability
of exact extraction. The example following \eqref{necext} illustrates
this distinction.

\tableofcontents
\clearpage

\section{Model and main results}\label{model}

Let $Y_1,Y_2,\ldots$ be independent observations with common law
$P$ on a measurable space $(E,\mathcal E)$. The law ranges over a
nonempty model $\cP$. For a fixed event $A$ we wish to estimate
$p=P(A)$. Each observation carries a binary mark $X_i=\ind_A(Y_i)$.
Write $S_l=\sum_{i=1}^l X_i$ and $Z_l=2S_l-l$.

Two properties of the model play different roles. The first lets
us vary the event probability along a Bernoulli family. The second
also lets us vary the distribution of the observations within each
side of the event.

\begin{definition}\label{lines}
The \emph{line condition} holds if every $P\in\cP$ lies on a segment
\[
  P_u=(1-u)P_0+uP_1\in\cP,\qquad
  P_0(A)=0,\quad P_1(A)=1,\qquad 0\le u\le1 .
\]
The endpoints may depend on $P$. A \emph{full model} consists of all
probability laws on $E$, or of all laws absolutely continuous with
respect to a fixed probability measure $\mu$. We require laws on both
sides of $A$, so in the second case $0<\mu(A)<1$.
\end{definition}

Every full model satisfies the line condition. For $0<P(A)<1$,
condition on $A^c$ and $A$ to obtain the two endpoints. If $P$ is
itself an endpoint, choose any admissible law on the opposite side.
We use product sigma fields throughout and take the empty product
to be a singleton.

A design $D$ uses a random seed $W$ with fixed law $\eta$,
independent of the entire sequence. The same measurable stopping
rule applies under every $P$. It selects a length
$L\in\{0,1,\ldots\}\cup\{\infty\}$, with $\{L\le l\}$ determined by
$W,Y_1,\ldots,Y_l$. For $0<B<\infty$, the budget constraint and the
minimax risk of the design are
\begin{equation}\label{budget}
 \sup_{P\in\cP}\E_P L\le B,\qquad
 R(D)=\inf_T\sup_{P\in\cP}\E_P(T-P(A))^2 .
\end{equation}
The budget ensures almost sure stopping under every law, even
though it imposes no bound on the realized length. We also write
$D$ for the terminal experiment, the family of laws of
$(W,L,Y_1,\ldots,Y_L)$ on the disjoint union of the record spaces.
The infimum ranges over estimators based on this record. Fresh
randomization is allowed. Clipping to $[0,1]$ and averaging over
that randomization cannot increase the risk.

Put $m=\lceil B\rceil$, $r=m-1$ and $w=B-r\in(0,1]$. The reference
experiment $D_*$ first draws an independent length $L_*$ with law
\begin{equation}\label{reference}
 \omega_r=1-w,\qquad\omega_m=w,\qquad
 \omega_l=0\quad(l\notin\{r,m\}),\qquad I=\{l:\omega_l>0\}.
\end{equation}
The output consists of $L_*$ and the ordered sample of that length.
At an integer budget, $w=1$ and $L_*=B$ almost surely. Write
$V_B=R(D_*)$ for the reference risk and $\ep_D=R(D)-V_B$ for the
excess risk.

\begin{definition}\label{tasks}
Write $D\simeq D'$ if each experiment can simulate the other
exactly by a Markov kernel common to all $P$. For a prescribed
success probability $s\in[0,1]$, we consider two tasks.
\begin{itemize}
\item \emph{Extraction.} A kernel applied to $D$ reports success or
failure. The subprobability law on success is $sD_*$ for every $P$.
\item \emph{Decomposition.} We require
$D\simeq sD_*\oplus(1-s)R_0$, with the branch observed. The residual
experiment $R_0$ carries a common measurable nonnegative length with expectation at most
$B$ under each $P$. It need not be an online stopping rule.
\end{itemize}
Zero-weight branches are omitted. Let $t_j(D)$ be one minus the supremum
of feasible $s$, $j\in\{\ext,\dec\}$. For a fixed model define
\[
 C_j(B)=\sup_{D:\,\ep_D>0} t_j(D)/\ep_D,\qquad j\in\{\ext,\dec\}.
\]
\end{definition}
The supremum ranges over all feasible designs, including the choice
of seed. The quantity $t_j(D)$ is the infimum of the failure
probabilities. This convention avoids assuming compactness of the
space of kernels. Whenever we exhibit a kernel, the stated guarantee
is attained. Both tasks concern terminal records. Reproducing each
decision as the experiment unfolds would impose a different constraint.

For $B>1/2$ let $c$ be the unique positive solution of
\begin{equation}\label{root}
  \E\frac{c^2-L_*}{(L_*+c)^2}=0 .
\end{equation}
Use the constants
\begin{equation}\label{cons}
\begin{aligned}
 a&=(r+c)(m+c), & \rho&=c/(1+c), & \alpha&=1+c/2,\\
 u_+&=\frac{2}{a(m+1+c)}, & \Dplus&=\frac4{\rho u_+},
 & M_j&=\frac{(\alpha)_j}{(2\alpha)_j}.
\end{aligned}
\end{equation}
Here $(x)_j$ is the rising factorial with $(x)_0=1$.
For $0<B\le1/2$ set $c=0$ and $\Dplus=4$.

\begin{theorem}[Risk and recovery]\label{main}
Under the line condition every feasible design satisfies $R(D)\ge V_B$,
where
\begin{equation}\label{value}
 4V_B=
 \begin{cases}
   \E[L_* /(L_*+c)^2],& B>1/2,\\
   1-B,& 0<B\le1/2 .
 \end{cases}
\end{equation}
Equality holds precisely when the law of $L$ is $\omega$ under every
$P$. In a full model this is also equivalent to $D\simeq D_*$ and to
extraction with probability one. More generally, in a full model a
decomposition exists with failure probability at most
$\min(1,K_B\ep_D)$, with $K_B$ explicit in \eqref{universal}.
\end{theorem}

\begin{theorem}[Sharp coefficients for short budgets]\label{short}
In every full model, with no restriction on the stopping horizon,
\begin{equation}\label{ctable}
\begin{array}{c@{\quad}cc}
\toprule
 B & C_{\ext}(B)& C_{\dec}(B)\\
\midrule
 0<B\le 1 & \Dplus/B & 2\Dplus/B\\[2pt]
 1<B\le2&2\Dplus/w&
 \displaystyle\max\left\{\frac{4\Dplus}{w},
        \frac{2c\Dplus}{(3+c)(1-w)}\right\}\\
\bottomrule
\end{array}
\end{equation}
The term containing $1-w$ in the denominator is omitted at $B=2$.
For each design and each task there is a kernel with failure at most
$\min\{1,C_j(B)\ep_D\}$. Each coefficient remains sharp even as
$\ep_D\downarrow0$.
\end{theorem}

\begin{theorem}[Sharp bound on the probability of a length deviation]\label{integer}
For integer $B=m\ge1$, under the line condition alone,
\begin{equation}\label{intbound}
 \sup_{P\in\cP}\PP_P(L\ne m)\le (2\Dplus/M_{m-1})\ep_D .
\end{equation}
The coefficient is optimal even for stopping rules that use only marks
and independent randomization.
\end{theorem}

\begin{theorem}[When the budget determines extraction]\label{allsep}
Fix $B>0$. The sharp extraction coefficient is the same in all full
models if and only if $B\le2$. For each $B>2$ the binary coefficient
is strictly smaller than that of any full model in which one side
supports $m+1$ disjoint measurable cells, each carrying an admissible
law.
\end{theorem}

The binary model observes only $X_i$ and contains all Bernoulli
laws. The cell condition in Theorem~\ref{allsep} suffices for strict
inequality. Whether fewer cells suffice is a separate question.
The proof in Section~\ref{separate} concerns extraction alone and
leaves open the corresponding boundary for decomposition.

\subsection{Which coefficients are determined?}
The table distinguishes sharp formulas from bounds on the unrestricted
coefficients. In the rich case, one side supports $m+1$ disjoint
measurable cells, each carrying an admissible law. For $2<B<3$,
Theorem~\ref{rich} also gives the exact decomposition coefficient
in every full model throughout $2.914\le B<3$.
\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
&\multicolumn{2}{c}{Binary}&\multicolumn{2}{c}{Rich}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Budget&Extraction&Decomposition&Extraction&Decomposition\\
\midrule
$0<B\le2$ &Thm.~\ref{short}&Thm.~\ref{short}&Thm.~\ref{short}&Thm.~\ref{short}\\
$2<B<3$ &Thm.~\ref{binary}&Thm.~\ref{binary}&Thm.~\ref{rich}&bounds, Thm.~\ref{rich}\\
integer $m\ge3$ &Prop.~\ref{marks}&Prop.~\ref{marks}&Thm.~\ref{richExt}&bounds\\
noninteger $B>3$ &bounds&bounds&bounds&bounds\\
\bottomrule
\end{tabular}
\end{center}
At $B=1$ the sharp pair is $(24,48)$ and the minimax value is
$1/16$. At $B=3$ the extraction coefficients are $D_+/M_2$ in
the binary model and $3D_+/(2M_2)$ in the rich case. The distinction
is invisible in the optimal risk. Even the sharp length bound
\eqref{intbound} tells us how often the length deviates, but says
nothing about which measurements appear in the exceptional records.

The table concerns a worst case over designs. For a fixed design in
a full model, Theorem~\ref{fixed} gives the largest reversible fraction
at every budget. For the worst-case coefficients, Theorems~\ref{finiteh}
and~\ref{alphabet} provide finite reductions. In particular, given
the relevant alphabet sizes and an algebraic budget, finite problems
enclose the decomposition coefficient to any prescribed relative
precision. The size of these problems can make computation expensive.

Finally, consider dominated convex models on standard Borel spaces
that satisfy the line condition. Theorems~\ref{character}
and~\ref{rare} characterize the existence of a linear guarantee for
decomposition at every budget and for extraction at noninteger
budgets above one. The extraction criterion at integers from two
onward remains open.

\section{A Bayes identity for stopped samples}\label{bayes}

The reference rule serves two purposes. At the independent length
$L_*$ it attains the benchmark risk. On each line a suitable prior
makes the same rule a posterior mean at every admissible stopping
time. This lets us isolate the cost of the stopping rule itself.

We first verify the calibration of the reference rule.
For $l>0$ the derivative of $(c^2-l)/(l+c)^2$ is $2l(c+1)/(l+c)^3$.
The term for $l=0$ is one. Thus the left side of \eqref{root}
increases strictly from $\omega_0-\sum_{l>0}\omega_l/l$ to one.
This proves the assertion about $c$. In particular $c=2B-1$ for
$1/2<B\le1$ and $c=\sqrt m$ for integer $B=m$.

Consider $T^0_l=\tfrac12(1+Z_l/(l+c))$, interpreting $0/0$ as zero.
Write $\theta=2p-1$. For $c>0$, four times the risk at fixed length
$l$ is
\begin{equation}\label{fixedrisk}
 \frac{l+(c^2-l)\theta^2}{(l+c)^2}.
\end{equation}
Indeed, $Z_l$ has mean $l\theta$ and variance $l(1-\theta^2)$.
Averaging over the independent length $L_*$ cancels the coefficient
of $\theta^2$, giving the constant in \eqref{value} by \eqref{root}. For $c=0$, four times the risk
averaged over $L_*$ is $B+(1-2B)\theta^2$, maximized at the endpoints.
In either case the worst-case risk of this rule under $D_*$ is $v$,
where $4v$ denotes the right side of \eqref{value}.

Now fix a line in the model. Let $d_l(w',y)$ indicate stopping at $l$ for seed
$w'$ and prefix $y\in E^l$. Relative to
$\eta\otimes(P_0+P_1)^{\otimes l}$ the density in stratum $l$ is
\begin{equation}\label{lik}
 d_l(w',y)\,p^{S_l(y)}(1-p)^{l-S_l(y)} .
\end{equation}
We use $0^0=1$. The stopping property places the entire effect of
the design in the first factor. In particular, the argument does not
require a binomial law for the count conditional on the stopping time.

For $c>0$ set $\Pi=\Be(c/2,c/2)$,
$d\nu(p)=4p(1-p)\dd\Pi(p)$ and $\xi=\nu/\rho=\Be(\alpha,\alpha)$.
Thus $\int p^j\dd\xi=M_j$. Let $\bd R(T,D)$ denote risk averaged
over the line with prior $\Pi$, and let $\E_\Pi$ include the data.

\begin{lemma}[Nonnegative remainder]\label{remainder}
For $c>0$,
\begin{align}
4(\bd R(T,D)-v)
 &=4\E_\Pi(T-T^0_L)^2+\frac{\rho}{a}\int F(P_p)\dd\xi(p),
 \label{gap}\\
 F(P)&=B-\E_P L+\E_P\frac{(L-r)(L-m)}{L+c}.\label{F}
\end{align}
For $c=0$, use the symmetric prior on the endpoints. The integral
term, including its prefactor, then becomes $\PP(L=0)-(1-B)$.
\end{lemma}
\begin{proof}
For $c>0$, \eqref{lik} gives a beta posterior with parameters
$S_L+c/2,L-S_L+c/2$ and mean $T^0_L$. With $\mathcal H$ denoting the
record, the beta second moment gives
\[
 \va(\theta\mid\mathcal H)
 =\frac{\E[1-\theta^2\mid\mathcal H]}{L+c}.
\]
These identities follow by integration on each stratum, even on an
arbitrary measurable observation space. The squared-loss decomposition
gives
\[
 4\bd R(T,D)=4\E_\Pi(T-T^0_L)^2
        +\rho\int \E_{P_p}(L+c)^{-1}\dd\xi(p).
\]
To compare the second term with its reference value, write
\[
 \frac a{l+c}=r+m+c-l+\frac{(l-r)(l-m)}{l+c}.
\]
Under $D_*$ the final fraction vanishes and the expected length
is $B$. Subtracting four times the risk of $T^0$ under $D_*$ gives \eqref{gap}.
Since $r$ and $m$ are consecutive integers, the final fraction is
nonnegative at every possible length. It grows at most linearly. For $c=0$,
one mark reveals the endpoint, and zero observations leave the prior
unchanged. The zero-length probability is independent of the law and
at least $1-B$.
\end{proof}

This proves $v=V_B$ and the risk lower bound in Theorem~\ref{main}.
Dropping the squared term from the Bayes identity and then taking the
infimum over estimators gives, on every line,
\begin{equation}\label{bayesineq}
 \int F(P_p)\dd\xi(p)\le (4a/\rho)\ep_D\qquad(c>0).
\end{equation}
This order of operations avoids any assumption that an optimal
estimator exists.

\section{From average risk to a uniform length bound}\label{uniform}

The preceding bound averages over a line. To control
each law separately, we retain only the first few decisions of the
stopping rule. Their probabilities are polynomials of bounded degree,
however long the experiment may run.

For $j\ge0$ put
\[
 D_j(P)=\min(j,B)-\E_P(L\wedge j),\quad D_{-1}=0,\quad h=D_r+D_m.
\]
The scalar deficit $D_j$ compares the expected length of the
reference experiment with that of the design after truncating both
at $j$. Every deficit is nonnegative by the budget constraint. In
particular,
\begin{equation}\label{deficits}
 D_r=\E_P(r-L)_+,\qquad D_m=B-\E_P L+\E_P(L-m)_+ .
\end{equation}
For $c>0$ define
\begin{equation}\label{nik}
 \M_{2k}=\left(1+\frac{2k}{c+2}\right)\frac{(c+2)_k}{k!},
 \qquad \M_{2k+1}=2\,\frac{(c+3)_k}{k!},\qquad H_B=\Dplus\M_r .
\end{equation}
For $c=0$ take $H_B=4$.

\begin{lemma}\label{length}
Under the line condition,
\begin{equation}\label{ql}
 \sup_P h(P)\le H_B\ep_D,\qquad
 e_D:=\max_{l\in I}\sup_P|\PP_P(L=l)-\omega_l|\le2H_B\ep_D .
\end{equation}
\end{lemma}
\begin{proof}
First assume $c>0$. On $l\ge m+1$, $(l-r)/(l+c)\ge2/(m+1+c)$.
On $l<r$ the same lower bound holds for $(m-l)/(l+c)$.
Unused budget enters the remainder with coefficient one. Thus
$F(P)\ge a u_+ h(P)$ and \eqref{bayesineq} gives
$\int h(P_p)\dd\xi(p)\le\Dplus\ep_D$.
The event $L\ge i$ uses only $i-1$ observations and the seed. On
each line its probability is a polynomial of degree at most $i-1$.
Since $\E_P(L\wedge j)=\sum_{i=1}^j\PP_P(L\ge i)$,
$p\mapsto h(P_p)$ is a nonnegative polynomial of degree at most $r$.
Lemma~\ref{polybound} bounds its maximum
in terms of its integral, giving the first inequality.
When $c=0$, $h$ is the constant
$\PP(L=0)-(1-B)$ and Lemma~\ref{remainder} applies directly.

For $l\ge0$ the second difference $D_{l+1}-2D_l+D_{l-1}$ is
$\PP_P(L=l)-\omega_l$. For $j\le r$ we have $D_j\le D_r$, while
$0\le D_{m+1}=D_m-\PP_P(L>m)\le D_m$. These inequalities give
the second bound, including $l=0$.
\end{proof}

We can now characterize equality in the risk bound. If $\ep_D=0$,
the probabilities on $I$ agree with the reference probabilities and
sum to one. Hence the length law is $\omega$ under each $P$.
Conversely, suppose the length law is $\omega$ throughout the model.
On a fixed line, \eqref{lik} yields numbers $b_{ls}\ge0$ with
\[
 \PP_{P_p}(L=l,S_L=s)=b_{ls}p^s(1-p)^{l-s},\qquad
 \sum_{s=0}^l b_{ls}p^s(1-p)^{l-s}=\omega_l .
\]
On the open interval divide by $(1-p)^l$ and compare coefficients
in $p/(1-p)$. It follows that $b_{ls}=\omega_l\binom ls$.
The identity extends to the endpoints by continuity. Thus the joint
law of the length and the mark count agrees with the reference law.
In particular, $T^0_L$ has precisely the reference risk at every $P$,
as asserted in Theorem~\ref{main}.

\subsection{A sharper bound at integer budgets}
At an integer budget we can exploit the signs of the coefficients
in the Bernstein basis. At $B=m$ the deficit $D_m=\E_P(m-L)_+$ is the mean of a nonnegative
function of the seed and the first $r=m-1$ observations. To sample
on a line, first draw the marks, then draw the observations
independently from the corresponding endpoint laws. Averaging the
function over the seed and these draws at each fixed mark count gives $b_j\ge0$ such that
\[
 D_m(P_p)=\sum_{j=0}^r b_j\binom rj p^j(1-p)^{r-j}.
\]
Under $\xi$ the integral of the $j$th basis polynomial is
$\pi_j=\binom rj(\alpha)_j(\alpha)_{r-j}/(2\alpha)_r$.
The ratio
\[
 \frac{\pi_{j+1}}{\pi_j}=
 \frac{(r-j)(\alpha+j)}{(j+1)(\alpha+r-j-1)}
\]
is at least one for $2j\le r-1$, since $\alpha\ge1$.
By symmetry $\min_j\pi_j=M_r$, also for $r=0$.
Every basis polynomial is at most one. Hence
\[
 M_r\sup_p D_m(P_p)\le M_r\sum_j b_j
 \le\int D_m(P_p)\dd\xi(p)\le\Dplus\ep_D .
\]
The expected overrun is at most the expected shortfall by the budget.
Since any deviation is at least one, \eqref{intbound} follows.
Section~\ref{perturb} proves sharpness. At $m=4$ this gives
$6300\ep_D$, since $c=2$, $\Dplus=630$ and $M_3=1/5$.

\section{Recovering the full record}\label{recovery}

The length bound controls the mass of each reference stratum.
To recover the observations themselves, we need to know how this
mass is distributed within the stratum. A random permutation makes
the relevant density symmetric, and we can undo the randomization
explicitly on any measurable observation space.
Write $y_\sigma=(y_{\sigma(1)},\ldots,y_{\sigma(l)})$ and define
\begin{equation}\label{bl}
 b_l(y)=\frac{1}{l!}\sum_{\sigma\in\mathfrak S_l}
        \int d_l(w',y_\sigma)\dd\eta(w').
\end{equation}
Recall that $D$ records both the seed and the original order.

\begin{lemma}[Symmetrization]\label{shuffle}
For every model, $D$ is equivalent to the family whose stratum $l$ is
$b_l(y)P^{\otimes l}(dy)$.
\end{lemma}
\begin{proof}
Forget the seed and apply a uniform independent permutation. Invariance
of the product measure gives \eqref{bl}. Conversely, given $(l,y)$ with
$b_l(y)>0$, sample $(\sigma,w')$ with density
\[
 \frac{d_l(w',y_\sigma)}{l!\,b_l(y)}
\]
relative to counting measure times $\eta$, and return $(w',l,y_\sigma)$.
Use any fixed output at denominator zero. The kernel is measurable by
integration of measurable sections. Multiplication by the input density
cancels the denominator, and a change of variables in each permutation
term returns the original law. The zero-density rows contribute nothing
to any term by nonnegativity. Repeated values count with multiplicity,
and the empty word has one permutation.
\end{proof}

\begin{theorem}[Largest reversible fraction]\label{fixed}
For a fixed design in a full model,
\begin{equation}\label{ratio}
 1-t_{\dec}(D)=
 \min_{l\in I}\frac{1}{\omega_l}
 \inf_{P\in\cP}\ \ess_{P^{\otimes l}} b_l .
\end{equation}
The infimum over laws gives a pointwise infimum in the all-laws case
and the $\mu^{\otimes l}$ essential infimum in the density case.
The supremum of successful fractions is attained.
\end{theorem}
\begin{proof}
Write $s$ for the right side. Integrating over each stratum and
summing gives $s\le1$. For any nonempty tuple, take the empirical
measure of its coordinates. The corresponding product measure gives
positive mass to every measurable set containing the tuple. In the density case $\mu$ belongs to
the model and dominates each law. These observations prove the two
interpretations, with length zero read directly.

On stratum $l\in I$ of the symmetrized experiment, accept with
probability $s\omega_l/b_l(y)$ wherever the denominator is positive,
capping at one and setting the probability to zero at a zero denominator.
Accept nowhere else. The accepted sublaw is $sD_*$. Keep the entire
symmetrized record on failure. Its length has unnormalized expectation
at most $B-sB$. Erase the flag and apply Lemma~\ref{shuffle} in reverse
to recover $D$.

For necessity, take any decomposition with success probability $s>0$.
We first show that reversibility forces the kernel to preserve the
counts in every finite partition on success. Fix $P$ with $0<P(A)<1$ and a finite partition refining the two sides
of $A$. Retain the $d\ge2$ cells of positive mass $p_i$. Replace their
masses by arbitrary strictly positive weights $q_i$ summing to one,
keeping the conditional laws fixed. The resulting law $Q$ belongs to the model.
For cell counts $n_i$ the input likelihood ratio is
$U=\prod_i(q_i/p_i)^{n_i}$, by the stopping property. In the forward
coupling the output likelihood ratio is
$V=\E_P(U\mid\text{output})$. With $\phi(x)=1/(1+x)$, conditional Jensen
gives $\E_P\phi(V)\le\E_P\phi(U)$. The reverse kernel gives the
opposite inequality. Equality and strict convexity imply $U=V$
almost surely in this coupling. This is the equality case of data
processing for a pair of measures \cite[Theorem~3.1]{Liese}.

On success, the output ratio has exponents given by the output
cell counts, since $s$ is constant. Intersect the probability-one
sets for a countable dense set of positive $q$. Continuity then
gives simultaneous equality on the open simplex.
Taking one coordinate to zero with the others bounded away from zero
identifies its exponent. Thus each count is preserved on success,
as is the total length.

It follows that the input mass of each count vector dominates the
mass of successful outputs with that vector. Within a count vector both the
symmetrized input and the target are uniform over ordered cell patterns.
Hence $b_lP^{\otimes l}\ge s\omega_lP^{\otimes l}$ on all
cell rectangles. A common finite refinement gives the inequality
on finite disjoint unions. The monotone class theorem gives the
inequality on the product sigma field. An endpoint law is dominated by
its mixture with an interior law, so the same almost sure inequality
holds there. This proves necessity.
\end{proof}

\subsection{From repeated laws to product measures}
The length bound controls integrals against identical factors.
To bound the reversible fraction we let the factors vary independently.
Let
\[
 A_0=1,\qquad A_l=\frac1{l!}\sum_{j=1}^l\binom lj j^l\quad(l>0).
\]
For $g=b_l-\omega_l$ and $Q_1,\ldots,Q_l$ in the full model, put
$Q_J=|J|^{-1}\sum_{j\in J}Q_j$ for nonempty $J\subseteq\{1,\ldots,l\}$.
Polarization \cite[Appendix~A]{Thomas} gives, for $l>0$,
\begin{equation}\label{polar}
 \int g\dd\bigotimes_{i=1}^l Q_i=
 \frac1{l!}\sum_{J\ne\varnothing}
 (-1)^{l-|J|}|J|^l\int g\dd Q_J^{\otimes l}.
\end{equation}
In the expansion, every term missing an index cancels. The remaining
terms agree by symmetry. For $l\in I$, each diagonal integral on
the right is bounded in absolute value by $e_D$, so the left side
has absolute value at most $A_l e_D$. In the all-laws model, taking
point masses gives the desired pointwise bound. For densities, take
the $Q_i$ to be restrictions of $\mu$ to arbitrary positive-measure
sets, normalized to have mass one. The resulting bound
$|\int_C g\dd\mu^{\otimes l}|\le A_le_D\mu^{\otimes l}(C)$ on rectangles
extends first to finite disjoint unions and then to all measurable sets
by a monotone class argument. Applying it to the two violating level
sets gives $|g|\le A_l e_D$ almost everywhere. Length zero is immediate.

Theorem~\ref{fixed} and Lemma~\ref{length} now prove the uniform guarantee with
\begin{equation}\label{universal}
 K_B=2H_B\max_{l\in I} A_l/\omega_l .
\end{equation}
The converse uses only extraction. Apply $T^0$ to the recovered
data on success and return $1/2$ on failure. For any extraction
with failure probability $t$ this gives
\[
 0\le\ep_D\le(1/4-V_B)t .
\]
This finishes Theorem~\ref{main}. It also shows that even a sequence
of extractions with $t\to0$ implies equivalence in the full model.

\subsection{A necessary condition for extraction}\label{necessity}
Even without reversibility, a successful output cannot contain
more observations from any given cell than the input supplied,
provided the model allows the cell masses to vary freely.

To see this, consider two or more laws supported on disjoint
measurable cells and all their mixtures, with finitely many components. Suppose the
target is a successful reference record with a specified cell count
vector $v$. Its probability at mixture weights $q$ is a fixed multiple
of $q^v=\prod_i q_i^{v_i}$. Each contribution from an input count
vector $a'$ is a nonnegative constant times $q^{a'}$. Indeed, fix
the cell sequence on the underlying infinite sample and integrate
the stopping indicator and the kernel over the seed and within-cell
observations for the given prefix. If $a'_i<v_i$, sending $q_i$ to zero with the other
coordinates bounded away from zero forces that constant to vanish.
Each term is bounded by the target even for an infinite sum. The
conclusion holds at boundary weights as well, by the individual
monomial representations. In particular on a line a successful
length-$l$ output needs an input of length at least $l$, and
\begin{equation}\label{necext}
 sw\le\PP_P(L\ge m) \qquad(P\in\cP).
\end{equation}

\begin{example}[Approximation without any exact branch]
In the binary model take $B=n+1$ and a design observing exactly
$n\ge1$ draws. The reference can simulate the design by deleting
its last draw. In the other direction append a Bernoulli draw with
success parameter $\hat p=S_n/n$. The total variation error is
$\E_p|\hat p-p|\le\sqrt{p(1-p)/n}\le1/(2\sqrt n)$. Yet \eqref{necext}
forces $s=0$ for extraction, so both failure probabilities equal one.
This comparison varies the budget with $n$.
\end{example}

\section{Budgets up to one observation}\label{one}
In a full model with a budget of at most one, the probability of
taking a first observation controls both recovery tasks.
Let $0<B\le1$, $a_0=\PP(L\ge1)$ and $z=B-a_0\ge0$.
By \eqref{necext}, $s\le a_0/B$. To attain equality, use the first
observation of every nonempty record, then thin the empty records to
mass $(a_0/B)(1-B)$. The decision to take the first observation precedes the draw, so
selection leaves its law unchanged. Thus $t_{\ext}=z/B$.

For each possible first value, consider the seed probability of
reaching a second observation, counting seeds that stop at zero
as failures to continue. The budget bounds the mean of this
probability by $z$ under every $P$. It is therefore at most $z$ pointwise or $\mu$-almost
everywhere. Hence $b_1\ge B-2z$, and $b_0\ge1-B$.
Theorem~\ref{fixed} gives $t_{\dec}\le\min(1,2z/B)$.
Here $D_m=z$ and $H_B=\Dplus$, so \eqref{ql} yields $z\le\Dplus\ep_D$. This proves both upper bounds.

\begin{prop}[The full tradeoff for budgets up to one]\label{envelope}
For fixed $a_0\in[0,B]$ the least possible risk $W(a_0)$ and both
worst failure probabilities above are attained by independent sampling
with probabilities at $0,1,2$ given by
\[
 \lambda=(1-a_0,(2a_0-B)_+,\min(a_0,B-a_0)).
\]
For $a_0\le(2+B)/5$ one has $4W(a_0)=1-a_0$. Otherwise
$4W(a_0)=\E_\lambda[L/(L+c_{a_0})^2]$ with $c_{a_0}$ solving
\eqref{root} for $\lambda$.
\end{prop}
\begin{proof}
The displayed law has mean $\min(2a_0,B)$. The first-observation
formula and \eqref{ratio} show that it attains both upper bounds
on failure.
The endpoint prior gives the lower bound $(1-a_0)/4$. Using the sample
mean for positive lengths and $1/2$ otherwise attains it if
$\lambda_1+\lambda_2/2\le 1-a_0$, exactly the first range.
In the remaining range $2a_0>B$ and the root is positive. The
corresponding estimator has constant risk under $\lambda$.
Consider its beta prior. All competing designs put the same mass
$1-a_0$ at zero. On the positive integers the line through the
values of $1/(l+c_{a_0})$ at one and two is a lower bound with
negative slope. Taking expectations and using $\E_P L\le B$ for
each $P$ therefore gives a lower bound attained by $\lambda$.
Integrating against the tilted prior shows that the posterior
variance term of any competitor is at least that of $\lambda$,
as required.
\end{proof}

For $B\le1/2$ this construction gives $\ep_D=z/4$ for all $a_0$.
For $B>1/2$, sharpness at $a_0\uparrow B$ follows from
Section~\ref{perturb} with $r=0$.

\section{Budgets between one and two}\label{two}

Assume $1<B\le2$ and a full model. The reference experiment
requires at most two observations. To control both recovery tasks
we also need to account for the decision to take a third.

Let $z=\PP(L=0)$. For a hypothetical first value $x$, let $q(x)$
be the seed probability of reaching the second observation.
For a pair of values $x,y$, let $\sigma(x,y)$ be the probability
of reaching the third observation, averaged over the seed and
both orders. A seed that stops earlier contributes zero. Define $d(x)=w+z-q(x)$. Then
\begin{align}
 b_1(x)&=1-w-2z+d(x),\nonumber\\
 b_2(x,y)&=w+z-\tfrac12(d(x)+d(y))-\sigma(x,y). \label{b2}
\end{align}
For laws $Q,H$ abbreviate
$d_Q=\int d\dd Q$, $\sigma_{QH}=\int\sigma\dd(Q\otimes H)$ and
$g_Q=d_Q-\sigma_{QQ}$. The budget gives
\begin{equation}\label{dg}
 d_Q=B-\E_Q(L\wedge2),\qquad
 g_Q=B-\E_Q(L\wedge3),\qquad 0\le g_Q\le d_Q.
\end{equation}
In particular $d\ge0$ pointwise or almost everywhere. Applying
$g\ge0$ to mixtures of $Q,H$ and clearing denominators gives, for all
$x,y\ge0$,
\[
 x^2g_Q+2xy\{(d_Q+d_H)/2-\sigma_{QH}\}+y^2g_H\ge0 .
\]
Minimizing over the ratio of the weights and taking limits when a
diagonal entry vanishes gives
\begin{equation}\label{cop}
 \sigma_{QH}\le(d_Q+d_H)/2+\sqrt{g_Qg_H}.
\end{equation}

\begin{prop}[Exact one-way fraction]\label{ext2}
Even with unbounded length,
\[
 1-t_{\ext}(D)=\min\{1-z,\ \inf_{P\in\cP}\PP_P(L\ge2)/w\}.
\]
\end{prop}
\begin{proof}
Both bounds follow from the length restriction in
Section~\ref{necessity}. To attain them, set $s$ equal to the right
side. As $\int q\dd P\ge sw$ for all laws in the model, $q\ge sw$
pointwise or almost everywhere. For records of length at least two,
retain the first pair with probability $sw/q(x)$, using only the
first value to make this choice. Since continuation is decided
before the second draw, the retained pairs have sublaw $swP^{\otimes2}$.
The remaining nonempty records have first-coordinate sublaw
$(1-z-sw)P$. Thin these to
$s(1-w)P$. Omit zero targets and cap probabilities on exceptional rows
as in Theorem~\ref{fixed}.
\end{proof}

\subsection{Charging the third observation}
Let $\kappa=2/(3+c)$ and $\lambda=1-\kappa$. Substitution into
\eqref{F} gives
\begin{align}
 F(P)&=2z/c+\kappa d_P+\lambda J(P),\label{cost2}\\
 J(P)&=g_P-(2+c)\E_P\frac{(L-3)_+}{L+c}\nonumber\\
     &=B-\E_PL+\E_P\frac{(L-3)_+(L-2)}{L+c}\ge0.\label{J}
\end{align}
To verify the first equality, write each deficit in \eqref{dg} as
unused budget plus expected overrun and compare the contributions
at $0,1,2$ and on $l\ge3$. Put $Z=\Dplus\ep_D-(3+c)z/c$.
By \eqref{bayesineq}, on every line,
\begin{equation}\label{zbd}
 \int(\kappa d_{P_p}+\lambda J(P_p))\dd\xi(p)\le\kappa Z .
\end{equation}
Since both terms in the integrand are nonnegative, $Z\ge0$.
For $Q,H$ on opposite sides, the mean $1/2$ of $\xi$ gives
$d_Q+d_H\le2Z$. Pair each endpoint law with a law on the opposite
side, then take mixtures to obtain $0\le d_P\le2Z$ for every $P$. Thus
$q\ge w+z-2Z$ and $z\le c\Dplus\ep_D/(3+c)$. Proposition~\ref{ext2}
yields $t_{\ext}(D)\le2\Dplus\ep_D/w$.

For two laws on opposite sides, \eqref{b2} and \eqref{cop} give
\begin{equation}\label{opposite}
 w-\int b_2\dd(Q\otimes H)
 \le d_Q+d_H+\sqrt{d_Qd_H}-z\le3Z-z .
\end{equation}
For two laws on the same side, bounding $d_Q$ and $d_H$
separately loses too much. To recover the sharp constant we retain
the contribution of $J$ in \eqref{zbd}.

\subsection{Two laws on the same side}
Fix $Q,H$ on one side and $O$ on the other. Set $M=(Q+H)/2$ and
$U(p)=pU+(1-p)O$ for $U=Q,H,M$. The symmetry of $\xi$ permits this
orientation on either side. An overbar denotes the average over
$U=Q,H$. Put
\[
 G=\bd{g_U},\quad d_*=\bd{d_U},\quad e=\sigma_{QH}-d_*,
 \quad H_0=g_M=(G-e)/2 .
\]
Expanding the quadratic terms gives
$\bd{g_{U(p)}}-g_{M(p)}=p^2(G-H_0)$.
The next bound relates the excess continuation probability $e$
to its cost on the two lines.

\begin{lemma}\label{long}
For these laws,
\[
 \int\bd{J(U(p))}\dd\xi(p)\ \ge\ \frac4{4+c} M_2 e,
 \qquad M_2=\frac{c+4}{4(c+3)} .
\]
\end{lemma}
\begin{proof}
Let $v_n(P)=\PP_P(L\ge n+1)$. This is an integral of a nonnegative
function against $P^{\otimes n}$. For $n\ge3$,
\begin{equation}\label{mixed}
 2^{2-n}\bd{v_n(U(p))}
 \le v_n(M(p))+2^{1-n}p^n\bd{v_n(U)} .
\end{equation}
To see this, expand the product law according to the
positions sampled from $U$ in the first $n$ draws. With $j\ge1$ such positions, $M^{\otimes j}$ dominates
$2^{1-j}(Q^{\otimes j}+H^{\otimes j})/2$. For $j<n$ this suffices,
and for $j=0$ the same integrand is averaged under the same law.
Only the term $j=n$ requires the correction shown. In particular
$2^{1-n}\bd{v_n(U)}\le v_n(M)$ at $p=1$.

Write $R_l=\sum_{n=3}^{l-1}2^{1-n}$, zero for $l\le3$ and
$(1-2^{3-l})/2$ for $l\ge3$. Integrate and sum \eqref{mixed}.
Since $\sum_{n\ge3}v_n(P)=\E_P(L-3)_+\le g_P$ and $M_n\le M_2$,
\begin{equation}\label{summed}
 2\int\bd{\E_{U(p)}R_L}\dd\xi(p)\le
 \int g_{M(p)}\dd\xi(p)+M_2 H_0 .
\end{equation}
Indeed, the summed correction is at most $M_2\sum_{n\ge3}v_n(M)$.
All terms are nonnegative, and the first-moment bound ensures
that the sums are finite.

The root equation gives $c\ge1$. For integer $l\ge4$,
\begin{equation}\label{scalar}
 \frac{(l-3)(l-2)}{l+c}\ge\frac4{4+c}(l-3-2R_l).
\end{equation}
Since $(4+c)/(l+c)$ is nondecreasing in $c$, it suffices to check
$c=1$. At that value, multiplying the difference by $5/4$ gives
\[
 \frac{l^2-13l+46}{4(l+1)}-2^{3-l}.
\]
This is zero at $4,5$. For $l\ge6$ the integer quadratic in the
numerator is at least four and $2^{l-3}\ge l+1$ by induction.
Equations \eqref{J} and \eqref{scalar} give
$J(P)\ge4(g_P-2\E_PR_L)/(4+c)$. Apply \eqref{summed} and the
quadratic identity above to obtain the lower bound
$4M_2(G-2H_0)/(4+c)=4M_2e/(4+c)$.
\end{proof}

If $e\le0$ then $2d_*+e\le4Z$. For $e>0$ average \eqref{zbd}
over the two lines. The integral of the linear term is
$\kappa(d_*+d_O)/2$. By Lemma~\ref{long} and
\[
 \lambda\frac4{4+c}M_2=\frac{1+c}{(3+c)^2}\ge\kappa/4
\]
we obtain $\kappa d_*/2+\kappa e/4\le\kappa Z$. Thus on the same side
\[
 w-\int b_2\dd(Q\otimes H)=2d_*+e-z\le4Z-z .
\]
Together with \eqref{opposite} this yields $b_2\ge w-4Z+z$, pointwise
or almost everywhere, by using point masses or normalized restrictions
on each side and the rectangle argument of Section~\ref{recovery}.
Also $b_1\ge1-w-2z$. Theorem~\ref{fixed} gives the decomposition
upper bound in \eqref{ctable}. At $w=1$ the reference law assigns zero mass to length one, so
the term from that stratum drops out.

\section{Sharpness via local changes in sample size}\label{perturb}

A single perturbation yields the lower bounds. It moves a small
amount of mass from one length to its two neighbours, preserving
the budget on every prefix. We first let the marks determine when
to move the mass. We then allow the rule to distinguish values
that carry the same mark.

Assume $c>0$.
Choose $k=r$ or, if $r\ge1$ and $w<1$, $k=r-1$. The baseline law
puts positive mass on $k+1$. Delay its length choice until after the
first $k$ observations. On the event that all $k$ marks are one, change
the probabilities at $k,k+1,k+2$ by
\begin{equation}\label{shift}
                 (\delta,-2\delta,\delta),
 \qquad 0<2\delta<\omega_{k+1}.
\end{equation}
For $k=0$ the event is certain. Define
\begin{equation}\label{gamma}
 u_k'=\begin{cases}
 u_+,&k=r,\\
 2/[a(r-1+c)],&k=r-1 ,
 \end{cases}
 \qquad \gamma_k=\rho u_k'M_k/4 .
\end{equation}

\begin{lemma}[Correction of the first variation]\label{correct}
For the designs \eqref{shift}, uniformly over any model satisfying
the line condition,
\[
 \ep_D=\delta\gamma_k+O(\delta^2)\quad(\delta\downarrow0).
\]
\end{lemma}
\begin{proof}
The risk of $T^0$ is exactly $V_B+\delta f(p)$, where, writing
$(\Delta_0,\Delta_1,\Delta_2)=(1,-2,1)$, we have
\begin{equation}\label{f}
 f(p)=p^k\sum_{i=0}^2\Delta_i
 \frac{[k+c/2-(k+c)p]^2+i p(1-p)}{(k+i+c)^2}.
\end{equation}
Conditional on the triggering prefix, the $i$ subsequent marks are
independent Bernoulli draws. Thus $f$ has degree at most $m+1$.
Only the new stratum outside $\{r,m\}$ contributes to \eqref{F},
with probability $\delta p^k$ and remainder $a u_k'$.
By \eqref{gap}, $\int f\dd\Pi=\gamma_k$, and $\delta\gamma_k$ is a
lower bound for the excess of any estimator.

To match this lower bound to first order, we make the coefficient
of $\delta$ constant in $p$. At length $m$ add $\delta v_j$ to
$T^0_m$ when $S_m=j$. This changes the first-order risk coefficient by
$\sum_{j=0}^m v_j\psi_j(p)$, where
\begin{equation}\label{basis}
 \psi_j(p)=2w\binom mj p^j(1-p)^{m-j}
       \left(\frac{j+c/2}{m+c}-p\right).
\end{equation}
Each $\psi_j$ has $\Pi$-mean zero by the posterior mean identity.
Their exact orders of vanishing at zero are $0,\ldots,m$, proving
linear independence. They span the codimension-one mean-zero subspace
of the polynomials of degree at most $m+1$. Choose $v_j$ to represent
$\gamma_k-f$. These coefficients are fixed as $\delta\to0$.

It remains to control the remainder uniformly in $P$. If
$|v_j|\le C$, the squared correction contributes at most
$\delta^2 C^2$. In the cross term, replacing the perturbed measure
at length $m$ by its baseline changes the integral by at most
$4C\delta^2$, since the length weight changes by at most $2\delta$.
Clipping cannot increase risk.
\end{proof}

For $k=r$, the law concentrated on the event side gives
$\PP_{P_1}(L=m)=w-2\delta$ and $\PP_{P_1}(L\ge m)=w-\delta$.
In a full model the first probability bounds the reversible
fraction by \eqref{ratio}, and the second bounds the extraction
fraction by \eqref{necext}. Divide the resulting lower bounds on
failure by the expansion in Lemma~\ref{correct} and let
$\delta\downarrow0$. Since $1/\gamma_r=\Dplus/M_r$ this gives
\begin{equation}\label{lowerall}
 C_{\dec}(B)\ge\frac{2\Dplus}{wM_r},\qquad
 C_{\ext}(B)\ge\frac{\Dplus}{wM_r}.
\end{equation}
At integer budgets $\PP_{P_1}(L\ne m)=2\delta$ on any line.
This proves sharpness in Theorem~\ref{integer} including $m=1$.
For $k=r-1$, the mass at $r$ on this endpoint is $1-w-2\delta$,
giving the additional bound
\begin{equation}\label{lowerlow}
 C_{\dec}(B)\ge\frac{2}{(1-w)\gamma_{r-1}} .
\end{equation}
For $m=2$ we have $M_1=1/2$ and
$\gamma_0=(3+c)/(c\Dplus)$ in \eqref{lowerlow}. For $m=1$, $M_0=1$.
Combining these conclusions with Sections~\ref{one} and~\ref{two}
completes Theorem~\ref{short}.

\begin{example}\label{numbers}
At $B=3/2$, clearing denominators in \eqref{root} gives
$c^4+3c^3+c^2-4c-3=0$. The larger term in the decomposition
bound is the first, since the ratio of the second to the first is
$c/[2(3+c)]$. Substitution yields
\[
 C_{\dec}=2C_{\ext}=\frac{16(1+c)^2(2+c)(3+c)}{c}.
\]
The decimal values in Section~\ref{intro} follow by bisection.
As the budget approaches two from below, the second term eventually
dominates. A fixed relative loss of the increasingly rare length-one
component then costs very little in risk. At two that component
disappears.
\end{example}

\subsection{Several values within one side}\label{labels}

A rule that can distinguish values within $A$ can concentrate the
perturbation on a small set of tuples. In a full model take $d\ge k$
disjoint measurable cells inside $A$, each supporting an admissible
law. Apply \eqref{shift} only when the first $k$ observations fall in
distinct designated cells. For the conditional
law $Q$ given $A$ let $q_i$ be the cell probabilities. The triggering
probability is $p^k H(Q)$, where for $k\ge1$
\[
 H(Q)=k!\sum_{i_1<\cdots<i_k}q_{i_1}\cdots q_{i_k},
 \qquad H_*=\max H(Q)=\frac{d!}{(d-k)!\,d^k}.
\]
To maximize $H$, one may allocate all mass to the $d$ cells.
At fixed sum of two coordinates, the elementary symmetric function
is nondecreasing in their product. Averaging any unequal pair
therefore preserves maximality and decreases the sum of squares.
A maximizer with least sum of squares must be uniform, and uniform
weights are attainable. Use $H=H_*=1$ for $k=0$.

\begin{prop}\label{labelprop}
The modified design has excess
$\delta H_*\gamma_k+O(\delta^2)$, uniformly over the full model.
Consequently the following lower bounds hold whenever one side
supports the number of disjoint cells indicated in each row.
\begin{align}
 C_{\ext}(B)&\ge \frac{2r^r}{m\,r!}\frac{\Dplus}{wM_r}
           &&(r\text{ cells},\ r\ge1), \label{extra}\\
 C_{\dec}(B)&\ge \frac{m^r}{m!}\frac{2\Dplus}{wM_r}
           &&(m\text{ cells}),\label{extra2}\\
 C_{\dec}(B)&\ge \frac{r^{r-1}}{r!}\frac{2}{(1-w)\gamma_{r-1}}
           &&(r\text{ cells},\ r\ge1,\ w<1).\label{extra3}
\end{align}
\end{prop}
\begin{proof}
Interchange marks if needed. A line attaining $H_*$ gives the Bayes
lower bound. The first variation of the uncorrected risk is $H(Q)f(p)$.
Write $J_k=\int p^k\dd\Pi$. The desired correction is
\[
 H_*(\gamma_k-f(p))+(H(Q)-H_*)
       \{\gamma_k p^k/J_k-f(p)\}.
\]
Represent the first part by \eqref{basis}. The polynomial in braces
has mean zero and is divisible by $p^k$. Its expansion therefore
uses only the $\psi_j$ with $j\ge k$, by their distinct orders of
vanishing.
For each such $j$, take the indicator that the first $k$ observations
with mark one in the length-$m$ record lie in distinct designated
cells. Subtract $H_*$ from the indicator and multiply by the
corresponding expansion coefficient. This implements the second correction since at baseline
the indicator has conditional mean $H(Q)$ given the mark sequence.
The combined first-order term is
$H_*\gamma_k+(H(Q)-H_*)\gamma_k p^k/J_k\le H_*\gamma_k$.
The same uniform remainder bound as before applies with a bound on
the combined coefficients. At $p=0$ the unused conditional law may
be assigned arbitrarily.

For $k=r,d=m$ a length-$m$ tuple in distinct cells has
$b_m=w-2\delta$. With $k=r-1,d=r$ the corresponding statement is
$b_r=1-w-2\delta$. Such tuples have positive probability under uniform
cell weights. Theorem~\ref{fixed} gives \eqref{extra2} and \eqref{extra3}.

For $k=d=r\ge1$ apply Section~\ref{necessity} to the $r$ supporting
laws and a law on the opposite side. Then give the $r$ supporting
laws equal weights and the opposite side weight zero. The chance that an independent $m$-tuple contains every
cell is $T=r\,m!/(2r^m)=mH_*/2$ since one cell is repeated.
To produce such a tuple the input must contain every cell and have
length at least $m$. The mass of qualifying length-$m$ inputs is
$wT-2\delta H_*$, and the entire length-$(m+1)$ mass is
$\delta H_*$. Hence $swT\le wT-\delta H_*$, giving \eqref{extra}.
\end{proof}

\subsection{Integer budgets with and without the full measurements}

\begin{prop}\label{marks}
Suppose $B=m\ge2$ and the model is full. If stopping uses only the
marks and the seed, the sharp extraction and decomposition
coefficients for full-record outputs are $\Dplus/M_r$ and $2\Dplus/M_r$, respectively.
For unrestricted stopping in the full model,
\begin{equation}\label{fullupper}
 C_{\ext}\le\frac{m^r}{m!}\frac{\Dplus}{M_r},\qquad
 C_{\dec}\le\frac{\Dplus}{m!}
     \left(\frac{m^r}{M_r}+\frac{m^m}{M_m}\right).
\end{equation}
\end{prop}
\begin{proof}
Set $U=\Dplus\ep_D$. On a hypothetical prefix of length $r$, let $d$
and $h'$ be the averages over permutations and seeds of $\ind_{\{L<m\}}$
and $(m-L)_+$, respectively. On a prefix of length $m$ let $v$ be
the analogous average of $\ind_{\{L>m\}}$. Put
$\bd d(y)=m^{-1}\sum_i d(y_{-i})$, deleting position $i$.
Then $b_m=1-\bd d-v$. If we instead retain and shuffle the first
$m$ values of every record reaching $m$, the density is $1-\bd d$.
Thus an upper bound on $\bd d$ controls extraction by thinning, and
an upper bound on $\bd d+v$ controls decomposition by
Theorem~\ref{fixed}. On every line the
$\xi$-averages of the product expectations of $d,h',v$ are at most
$U$, by $d\le h'$, \eqref{deficits} and the budget.

For mark-based stopping use subscripts for counts of ones.
Section~\ref{uniform} gives $\sum_j d_j\le\sum_j h'_j\le U/M_r$.
On the two constant words, $v_0\le h'_0$ and $v_m\le h'_r$
by the endpoint budgets. For $1\le j<m$,
\[
 \bd d_j=\frac{j d_{j-1}+(m-j)d_j}{m}
 \le\frac{m-1}{m}\frac{U}{M_r}.
\]
The least interior beta-binomial weight at degree $m$ is the weight at
one, $m\alpha M_r/(2\alpha+m-1)$, by the same ratio calculation.
Hence $v_j\le(m+1)U/(m M_r)$, since $\alpha\ge1$.
This proves the two bounds. The examples in \eqref{lowerall} use only
marks and force the same coefficients.

For unrestricted stopping consider either $f_r=d$ or $f_m=v$.
Assign laws $Q_1,\ldots,Q_m$ to positions, each supported on one side,
with $j$ positions inside and $k=m-j$ outside. Average the laws on each
side to form the two endpoints, choosing an arbitrary admissible
endpoint on a missing side. In the product expansion of $P_p^{\otimes n}$
retain only the ordered choices of $n$ distinct position indices.
The omitted integrals are nonnegative. A choice with $a'$ inside and
$b'$ outside has $\xi$-averaged coefficient
\[
 \frac{(\alpha)_{a'}(\alpha)_{b'}}{(2\alpha)_n j^{a'} k^{b'}}
 \ \ge\ \frac{M_n}{m^n}.
\]
To see this, the sequence $u_i=i^i/(\alpha)_i$ starts at one and
has nondecreasing ratios $(i+1)(1+1/i)^i/(\alpha+i)$, with the
power interpreted as one at zero. Both factors are nondecreasing,
the power by binomial expansion. Hence $u_{a'}u_{b'}\le u_n$.
For $n=m$ this suffices. For $n=r$ one denominator base has increased
by one, costing at most $(1+1/n)^n=(m/n)^n$.

There are $m!$ choices in either case. Their mean integral is the
integral of $\bd d$ or $v$ against $\bigotimes_i Q_i$. Thus these
integrals are at most $m^nU/(m!M_n)$. Point masses or the rectangle
argument on each pattern of sides give the required bounds.
\end{proof}

With $r$ distinguishable cells on one side, the ratio of the upper
bound for extraction in \eqref{fullupper} to the lower bound in
\eqref{extra} is $(1+1/r)^r/2<\exp(1)/2$. At $m=3$ the two multipliers
of $\Dplus/M_2$ are $3/2$ and $4/3$. Even the lower bound exceeds the binary
constant. The length bound in Theorem~\ref{integer} therefore cannot
by itself capture the cost of recovering the full measurements.

\section{Controlling the relative error of truncation}\label{truncate}

Near an optimal design, the denominator in the ratio defining
$C_j$ can be arbitrarily small. An additive bound on the cost of
truncation would then give no uniform control of the coefficient.
We show that the cost is at most an explicit multiple of the excess
risk itself. In a fixed full model, let $C_{j,T}$ denote the same
supremum restricted to designs that stop by an integer horizon $T>m$.

\begin{theorem}[Truncation at relative precision]\label{finiteh}
For $j=\ext,\dec$ the sequence $C_{j,T}$ is nondecreasing with
limit $C_j$, and
\begin{equation}\label{truncineq}
 C_{j,T}\le C_j\le (1+\beta_T)C_{j,T},\qquad
 \beta_T=H_B\min_{m\le k<T}
 \frac{1}{4(k+1-m)(1+\sqrt{T-k})^2}.
\end{equation}
One can replace $H_B$ by $\Dplus/M_r$ for integer $B$.
In particular $\beta_T\le H_B/[4\lfloor(T+1-m)^2/4\rfloor]$.
\end{theorem}
\begin{proof}
Stop at $L\wedge T$ and retain the seed to form $D^T$.
A kernel can perform this truncation on the original record, so
$t_{\ext}(D)\le t_{\ext}(D^T)$. Also
$t_{\dec}(D)=t_{\dec}(D^T)$ by \eqref{ratio} since the weights $b_l$ for
$l\in I$ are unchanged.
The seed and the length-$T$ prefix determine whether the original
rule would have continued.

Fix $m\le k<T$. Keep an arbitrary original estimator on $L\le T$.
On $L>T$, use the fixed-size minimax estimator $U$ based solely on
observations $k+1,\ldots,T$. On the underlying infinite i.i.d.\ sequence, $U$ is defined even for paths that stop earlier.
The additional risk is bounded by
\begin{align*}
 \E_P[\ind_{\{L>T\}}(U-p)^2]
 &\le \E_P[\ind_{\{L>k\}}(U-p)^2]\\
 &=\PP_P(L>k)\frac{1}{4(1+\sqrt{T-k})^2}.
\end{align*}
Enlarging the event from $L>T$ to $L>k$ is crucial. The latter
is decided before the block used by $U$, so independence and
\eqref{fixedrisk} give the equality. Equations \eqref{deficits} and \eqref{ql} imply
\[
 (k+1-m)\PP_P(L>k)\le\E_P(L-m)_+\le H_B\ep_D .
\]
For integer $B$ use the bound on $D_m$ in Section~\ref{uniform}.
Taking the infimum over original estimators proves
$\ep_{D^T}\le(1+\beta_T)\ep_D$. If the truncated excess vanishes, both failure probabilities
vanish by Theorem~\ref{main}. Otherwise the definition of $C_{j,T}$
applies directly. This proves \eqref{truncineq}. The last estimate follows
by balancing the positive integers $k+1-m$ and $T-k$ with sum
$T+1-m$. Monotonicity follows from inclusion of design classes.
\end{proof}

\begin{example}
At $B=4$ the improved factor uses $\Dplus/M_3=3150$.
Taking $T=565$ gives $3150/(4\cdot281^2)<0.01$.
Thus the relative error due to truncation alone is less than one
percent. The finite optimization may still be large.
\end{example}

\subsection{A finite real-algebraic problem}

Fix an alphabet of $d$ distinguishable cells, with at least one on
each side, and the full simplex of weights $q=(q_i)$. For an ordered
word $y$ write $a(y)$ for its cell count vector,
$|a|=\sum_i a_i$, and $N(a)=|a|!/\prod_i a_i!$.
At the empty word and each word of length at most $T$, introduce
variables $h_y$ and $z_y$ in $[0,1]$. Impose
\begin{equation}\label{tree}
 \sum_{i=0}^T h_{y_{1:i}}=1\quad(|y|=T),\qquad
 \sum_y |y| h_y q^{a(y)}\le B\quad(q\text{ in the simplex}).
\end{equation}
All sums over words include the empty word. The variable $h_y$ is
the unconditional mass of seeds that stop at the prefix $y$, and
$z_y$ is the estimate reported there. To realize any feasible
assignment of stopping masses, use a single uniform seed and assign
successive subintervals of lengths $h_{y_{1:i}}$ along each path. For fixed $h$,
$R(h)$ is the minimum over $z$ of the maximum over $q$ of
\begin{equation}\label{riskfinite}
 \sum_y h_y q^{a(y)} (z_y-\textstyle\sum_{i\in J_A}q_i)^2 ,
\end{equation}
where $i\in J_A$ means that cell $i$ lies on the event side. Given a stopped word, the seed has a known law independent of $q$.
Averaging the estimate over this law cannot increase risk. The finite
optimization attains both extrema by compactness and continuity.

Let $H_a=\sum_{y:a(y)=a}h_y$. By Lemma~\ref{shuffle} the input
is equivalent to its count vector, which has mass $H_a q^a$.
For decomposition use \eqref{ratio} with $b_{|a|}=H_a/N(a)$
on type $a$. For extraction maximize $0\le s\le1$ over $x_{ab}$
satisfying
\begin{align}
 &x_{ab}\ge0,\quad \sum_{b}x_{ab}\le H_a,\quad
 x_{ab}=0\text{ unless }b\le a\text{ coordinatewise},\label{lp}\\
 &\sum_a x_{ab} q^a=s\omega_{|b|}N(b)q^b
          \quad(|b|\in I,\ q\text{ in the simplex}).\label{lpid}
\end{align}
Only $|a|\le T$ and $|b|\in I$ occur. The restriction on $b$
follows from Section~\ref{necessity}. Conversely, on any positive input row,
select type $b$ with probability $x_{ab}/H_a$ and output its entries
in uniform random order. The unused probability corresponds to
failure. Thus the constraints are exact. To make them finite,
multiply each monomial
of degree $n$ by $(\sum_i q_i)^{T-n}$ and equate coefficients.
Homogeneous polynomials agreeing on the simplex agree on the positive
orthant by scaling, so \eqref{lpid} is a finite collection of linear
equalities.

For either task write $C_{j,T}^{(d_0,d_1)}$ for the supremum of the ratio
on this alphabet, with $d_i$ cells of mark $i$.
For algebraic $B$, the calibration $c$ (zero for $B\le1/2$) and $V_B$ are real algebraic.
The assertion that a proposed coefficient works for all designs is a
first-order formula over the reals by \eqref{tree}--\eqref{lpid} and
the positive-denominator restriction. Real quantifier elimination
\cite{BPR} yields an algebraic supremum. The argument requires no
extension of the ratio to designs of zero excess.

\begin{remark}[A short-horizon test]\label{cap}
When $L\le m$, the linear program reduces to one inequality for
each length-$m$ tuple $y$, namely
\begin{equation}\label{exactm}
 b_m(y)\ge sw+\frac1m\sum_{i=1}^m
            [s(1-w)-b_r(y_{-i})]_+ .
\end{equation}
For necessity, first consider a finite alphabet. Outputs of length
$m$ can come only from inputs of their own type. An output type
$a$ of length $r$ can draw at most $N(a)b_r(a)q^a$ from inputs of
length $r$. Any shortfall must be supplied from length $m$. Homogenizing with one power of
$\sum q_i$ gives \eqref{exactm}, since
$N(a)/N(a+e_i)=(a_i+1)/m$. Conversely, use the available length-$r$
mass first, and from each symmetrized length-$m$ record reserve $sw$
units of density for that whole tuple. For each position, consider the shorter tuple obtained by deleting
that position. Allocate to this output one $m$th of its remaining
density deficit. Divide the allocations by the available density
where it is positive. Integration in the deleted coordinate proves sufficiency.
The same formula holds pointwise or almost everywhere in full models. In the all-laws case take the finite set of distinguishable entries of each
tuple, use one representative per class, and add a point on the other
side if needed. For densities average on finite cells as below and pass
to the $L^1$ limit, using that positive part is Lipschitz.
For example, let $B=3$. Take two observations and a third exactly
when the two marks agree, then stop. The minimum probability of
reaching three is $1/2$. On a triple with both marks present,
only one of the three pairs agrees. Hence \eqref{exactm} gives
a maximum extraction probability of $1/3$.
\end{remark}

\subsection{Which alphabets are needed?}
Call $(d_0,d_1)$ feasible if on each side $i$ there exist $d_i\ge1$
pairwise disjoint measurable cells supporting admissible laws.
Any unused portion of each side can be merged into one chosen cell.

\begin{theorem}[Alphabet reduction]\label{alphabet}
For every full model and $T>m$,
\begin{equation}\label{smallalph}
 C_{\dec,T}=\max_{\substack{(d_0,d_1)\ \mathrm{feasible}\\
                              d_0+d_1\le m+1}}
                  C_{\dec,T}^{(d_0,d_1)} .
\end{equation}
For the model of all densities with respect to a probability measure,
\begin{equation}\label{largealph}
 C_{\ext,T}=\sup_{(d_0,d_1)\ \mathrm{feasible}} C_{\ext,T}^{(d_0,d_1)} .
\end{equation}
The latter statement also covers all laws on a countable discrete
space. No bound of $m+1$ is asserted in \eqref{largealph}.
\end{theorem}
\begin{proof}
A categorical design lifts to the full model by reading the cell labels.
The same estimator applied to the labels shows that the lift has
no greater risk. For the reverse inequality, restrict the model to
mixtures of fixed within-cell laws. Given the labels, a known kernel
generates the full observations in this submodel. Any recovery for the lift would give recovery on the
categorical submodel by simulating those observations and reading output
labels, with equivalence of the reference experiments there.
Thus the full-model constants dominate the indicated finite ones.

Conversely, restrict a given design to mixtures of fixed laws on disjoint
cells, simulating the within-cell draws by a tape in the seed. The
result is a categorical design of no greater risk or cost. Its
symmetrized weights are the product averages of the original $b_l$ on
the corresponding cells. Extra unused tape is immaterial by
Lemma~\ref{shuffle}.

For decomposition, choose a length $l$ attaining the minimum
in \eqref{ratio}. In the
all-laws case choose a tuple approaching the infimum. Distinguishable
points of this finite tuple can be separated by a finite measurable
partition refining $A$. Indistinguishable points have identical effects
on any measurable section and can share a representative. Take point
masses at representatives and, if necessary, add one cell on the
missing side. At most $m+1$ cells suffice, also at $l=0$, where two
cells can be used.

For densities take finite partitions refining $A$ for which product-cell
averages converge to $b_l$ in $L^1(\mu^{\otimes l})$. To construct such partitions, approximate by finite sums of
rectangle indicators and refine by every coordinate set in the
approximation. Averaging is a contraction in $L^1$. A set where $b_l$ is within any
positive tolerance of the essential infimum has positive measure.
Consequently there is a cell tuple whose average approaches that
infimum, to within twice the tolerance. Keep only the represented
cells, adding one on the missing side if necessary, with their
normalized restrictions of $\mu$. We thus obtain categorical designs whose failure probabilities
fall short of the original one by at most an arbitrarily small
amount, and whose excess risks never exceed the original excess. Applying the
finite bounds before sending the tolerance to zero proves
\eqref{smallalph}.

For extraction in the density model, we combine the solutions for
finite partitions by compactness. Let $C$ be the right side of
\eqref{largealph}. It is finite by \eqref{universal}. Fix a design
and put $s=(1-C\ep_D)_+$. Every finite partition refining $A$ admits
a categorical extraction at this common $s$, since the restricted
excess is no greater and the finite program attains its optimum.
Ignore null cells. Work with the symmetrized input of
Lemma~\ref{shuffle}. For each $n\le T$ and subset
$J\subseteq\{1,\ldots,n\}$ of size in $I$ introduce a function
$f_{n,J}\in L^\infty(\mu^{\otimes n})$ with
\[
 f_{n,J}\ge0,\qquad\sum_J f_{n,J}\le1 .
\]
It specifies the probability of retaining exactly those positions,
then permuting the retained positions uniformly. This feasible set
is compact in the finite product of weak-star topologies by
Banach--Alaoglu and closedness of the order constraints.

Impose the output identities for each length in $I$, every nonnegative
simple density of integral one and every measurable output rectangle.
For any one such test, the success probability is a finite sum of
pairings of the $f_{n,J}$ with integrable functions obtained by
multiplying $b_n$ by the product density and the permutation average of
the output indicator. Each test is therefore weak-star closed.
For any finite collection of tests, take the common refinement of
$A$ and all sets appearing in the tests. The categorical solution \eqref{lp}--\eqref{lpid}
implements all these tests simultaneously by choosing a subset of
positions with the prescribed labels whenever a type $b$ is selected.
There are enough positions since $b\le a$. Only labels enter the
selection, and for the selected tests all output rectangles are unions
of cell patterns. This proves the finite intersection property.

Choose a common solution, using measurable representatives and
setting violating rows to zero on the common null sets. It defines
a kernel. For each simple input density equality on rectangles gives
equality on the product sigma field. Approximation in $L^1$ extends
this to all densities, since the $L^1$ difference of two $n$-fold
product densities is bounded by $n$ times the one-coordinate
difference. This proves \eqref{largealph}. A full-support probability
on a countable discrete space dominates all its laws.
\end{proof}

The size of the alphabet now determines what can be computed
with a certified relative error.
Equation~\eqref{smallalph} and Theorem~\ref{finiteh} give a finite
two-sided approximation scheme for decomposition, even for an
infinite alphabet, once feasible sizes through $m+1$ are known.
The same holds for extraction on a fixed finite alphabet.
Equation~\eqref{largealph} on a general density model leaves a supremum
over alphabet sizes, with no error bound for truncating that supremum.
For the all-laws model on a general uncountable space,
Theorem~\ref{finiteh} still controls the horizon. The weak-star step
above uses a single dominating measure.

\begin{prop}[One extra observation]\label{oneextra}
For an integer budget $m$, a full model, and $L\le m+1$,
extraction with probability $s$ is feasible exactly when
\begin{equation}\label{eqextra}
 \frac{1}{m+1}\sum_{i=1}^{m+1}[s-b_m(y_{-i})]_+\le b_{m+1}(y)
\end{equation}
pointwise in the all-laws model or $\mu^{\otimes(m+1)}$-almost
everywhere in the density model.
\end{prop}
\begin{proof}
On a finite alphabet, for output type $b$ of length $m$, the input
of that length can supply at most $N(b)b_m(b)q^b$. Shorter inputs
cannot contribute. Equation~\eqref{lpid} then forces the length-$(m+1)$
row $a=b+e_j$ to allocate at least $N(b)[s-b_m(b)]_+$ to type $b$,
by equating coefficients after multiplication by $\sum_i q_i$ on
the degree-$m$ terms. Divide the row constraint by $N(a)$, using
$N(b)/N(a)=a_j/(m+1)$. This is \eqref{eqextra}.
For the all-laws model, use mixtures of point masses on the finitely
many distinguishable entries of the tuple, adding an opposite-side
law if needed. For densities use the product-cell $L^1$ approximation
in Theorem~\ref{alphabet} since pullback by deletion preserves $L^1$ norms
and taking positive parts is a contraction.

For sufficiency, retain density $\min(s,b_m)$ at length $m$ and
use the term indexed by
$i$ in \eqref{eqextra}, including the factor $1/(m+1)$, as density for
deleting position $i$ at length $m+1$. Normalization and integration
in that coordinate supply precisely the missing density.
\end{proof}

\begin{example}[When the fourth observation helps]\label{fourth}
Take $B=3$ and the perturbation of Proposition~\ref{labelprop}
with $k=2$, $d=3$ and $\delta=1/10$. Call the three designated cells
labels and treat observations outside them as unlabelled. On a triple
let $u$ be the fraction of its three pairs that have distinct labels.
Then $b_3=1-2\delta u$. On a quadruple let $u_i=u(y_{-i})$.
We have $b_4=\delta\sum_i u_i/4$.
For $t=1-s$, \eqref{eqextra} becomes
\[
                 \sum_i[2u_i-t/\delta]_+\le\sum_i u_i .
\]
A quadruple with label multiplicities $(2,1,1)$ gives
$(u_i)=(1,1,2/3,2/3)$ up to permutation, forcing $t/\delta\ge5/6$.
At equality this quadruple satisfies the constraint. A quadruple with three
distinct labels and one unlabelled value gives $(1,1/3,1/3,1/3)$,
also feasible. In all other cases each $u_i\le2/3$, which suffices
term by term. Thus the exact success probabilities for extraction and
decomposition are respectively $11/12$ and $4/5$. Truncating the
records to three before extracting would give only $9/10$.

With just two designated labels each $u_i\le2/3$ and $(2,2)$ attains
that bound in every deletion. The same proof gives $t/\delta=2/3$
at optimum, hence success probabilities $14/15$ and $13/15$.
These calculations give exact comparisons for the designated
designs. Determining the worst-case coefficients requires a bound
over all designs.
\end{example}

\section{The role of an extra cell at integer budgets}\label{sharpExt}
For $m\ge3$ put $H_*=m!/m^r$ and $J_j=\int p^j\dd\Pi$.
In Proposition~\ref{labelprop} we changed the stopping rule on paths
with distinct labels. Here we reserve one more cell to decide whether
to extend the sample by one or two draws. This refinement attains the
upper bound for unrestricted extraction at each integer budget and
gives a lower bound throughout the preceding open interval.

\begin{theorem}\label{richExt}
Let $m\ge3$. Suppose that, in a full model, one side of $A$ supports
$m+1$ disjoint measurable cells, each carrying an admissible law.
Then
\[
 C_{\ext}(B)\ge \frac{m^{m-1}}{m!}\frac{\Dplus}{w M_{m-1}} .
\]
Equality holds at every integer budget $B=m$.
\end{theorem}
\begin{proof}
By \eqref{fullupper} it suffices to prove the lower bound.

\emph{The stopping rule.} We may take all the cells inside $A$.
Designate $m$ cells as labels and let $Z$ comprise the remaining cell
and any unused part of the event. Put $z=Q(Z)$, where $Q$ is the
conditional law given $A$, chosen arbitrarily at $p=0$.
Taking $k=r$ and $d=m$ in Proposition~\ref{labelprop}, we see that
the first $r$ observations carry $r$ distinct labels with probability
$p^r H$, where
\[
 H \le H_*(1-z)^r,\qquad H_*=m!/m^r .
\]
Choose $0<2\delta<w$. Modify only the branch of planned length $m$
and only if the first $r$ observations have distinct labels. Move
one portion of mass $\delta$ to length $r$. Reserve a disjoint portion
of mass $\delta$ for the following rule. If $Y_m\in Z$, stop at $m$.
Otherwise take one more observation and, only if $Y_{m+1}\in Z$,
take a final observation at $m+2$. These masses refer to the
original randomization, before conditioning on the planned length.
On the reserved portion the expected increase in length per unit
mass is $(1-pz)(1+pz)\le1$. The earlier stop offsets this increase,
so the design respects the budget.

\emph{The cost of extraction.} Consider the mixture that assigns
mass $1-t$ to $Z$ and mass $t/m$ to each label. Apply the count restriction of
Section~\ref{necessity} to this family of cell laws and their
arbitrary mixtures. A length-$m$ output containing all labels must
come from an input containing all labels. Its probability under the
successful sublaw is $s w m!(t/m)^m$. Inputs whose first $m$ draws
contain all labels and reach $m$ have probability
$(w-\delta)m!(t/m)^m$. Any other qualifying input has length
greater than $m$. Its first $m$ draws must then all be labels,
and at least one of the next two draws must be a label. The total
probability of these other inputs is at most
$t^m[1-(1-t)^2]\le2t^{m+1}$, as we see by counting both subsequent
draws on the hypothetical tape even if the rule stops earlier.
Dividing by the corresponding all-label probability
for the independent sample and letting $t\downarrow0$ gives $1-s\ge\delta/w$.

\emph{The change in risk.} We first evaluate the modified design
using the posterior mean $T_l^0$ at each length. Write
\[
 N=m+c,\qquad b=1-\frac c{2N},\qquad b'=1-\frac c{2(N+1)}.
\]
If the current posterior mean is $u$ and the current posterior mass
is $n$, then, at fixed $p$, the conditional expected reduction in squared
loss from one further draw is
\[
 W_n(u)=\left(1-\frac{n^2}{(n+1)^2}\right)(u-p)^2
             -\frac{p(1-p)}{(n+1)^2}.
\]
Relative to the ordinary shift \eqref{shift}, the deleted draw after
$Y_m\in Z$ costs $W_N(b)$. The extra draw after
$Y_m\notin Z$, $Y_{m+1}\in Z$ saves
$W_{N+1}((Nb+X_m)/(N+1))$. Therefore the exact risk is
\[
 V_B+\delta H\{f(p)+p^m zG(p,z)\},
 \quad
 G=W_N(b)-\E W_{N+1}\!\left(\frac{Nb+X}{N+1}\right)
                         +pz W_{N+1}(b'),
\]
where $X$ is Bernoulli with parameter $p$ and $f$ is given by
\eqref{f}. The expectation includes every possible $m$th draw.
The last term cancels the contribution from $Z$. With
\[
 \lambda_0=1-\frac{2N^2}{(N+1)^2}+\frac{N^2}{(N+2)^2}
      =\frac{2(3N^2+6N+2)}{(N+1)^2(N+2)^2},\qquad
 \kappa_0=\frac{2N+3}{(N+2)^2},
\]
the first two terms of $G$ simplify to
$\lambda_0(b-p)^2-2p(1-p)((N+1)^{-2}-(N+2)^{-2})$.

\emph{A pointwise bound.} We control the extra term in the risk
by the loss in the probability of seeing distinct labels. We claim
\begin{equation}\label{richMajor}
 H z p G(p,z) \le (H_*-H)\,\lambda_0(b-p)^2/r .
\end{equation}
Indeed,
\[
 p^2 W_{N+1}(b')\le
 \kappa_0 \frac{N^2}{(N+1)^2}(b-p)^2
 \le \frac m2\lambda_0(b-p)^2 .
\]
For the first inequality use $(N+1)(b'-p)=N(b-p)+1-p$.
For $p\le1/2$ we have $p\le N(b-p)$, so
$p[N(b-p)+1-p]\le N(b-p)$. For $1/2\le p<1$,
Cauchy--Schwarz gives
\[
 p^2[N(b-p)+1-p]^2\le pN^2(b-p)^2+p^2(1-p).
\]
The last term is absorbed by the variance term since
$(2N+3)/(N+1)^2\le1/2\le p$, using $N\ge4$.
The endpoint $p=1$ follows by continuity.
The second inequality reduces to
$m-2c-3+6m/N+2m/N^2\ge0$. Here $c\le\sqrt m$ by the
root equation, $m-2c\ge3-2\sqrt3$ and
$m/N\ge3/(3+\sqrt3)$. Consequently
$pG\le\lambda_0(b-p)^2(1+mz/2)$. Writing $x=1-z$,
the arithmetic--geometric mean inequality and convexity give
\[
 \sum_{j=0}^{r-1}x^j
 \ge r x^{(r-1)/2}
 \ge r x^r(1+mz/2),
\]
where the second inequality for $x>0$ is $x^{-m/2}\ge1+mz/2$.
This proves \eqref{richMajor} by the bound on $H$.

\emph{Correcting the estimator.} Under $p^r\dd\Pi/J_r$, write
$\mu_0=(r+c/2)/(r+c)$ and $v_0=\mu_0(1-\mu_0)/N$ for the mean
and variance of $p$, respectively.
The definitions give $\gamma_r/J_r=2v_0/[N(N+1)]$.
In particular,
\[
 \frac{\lambda_0\{v_0+(b-\mu_0)^2\}/r}{\gamma_r/J_r}
 =\frac{Z_0(N)}{r}\left(1+\frac{c}{N(2N-c-2)}\right)\le1,
 \quad
 Z_0(N)=\frac{N(3N^2+6N+2)}{(N+1)(N+2)^2}.
\]
To verify the inequality, note that $c/N\le1/(1+\sqrt3)<3/8$ and
$2N-c-2\ge4$, so the factor in parentheses is at most $35/32$.
The derivative of $Z_0$ is positive, with numerator
$9N^3+26N^2+22N+4$ over $(N+1)^2(N+2)^3$.
It therefore suffices to use $Z_0(19/4)=29849/16767$ for $m=3$,
$Z_0(6)=219/112$ for $m=4$ and $Z_0(N)<3$ for $m\ge5$.

We may thus choose $A_0(p)=\lambda_0(b-p)^2/r+d_0$ with $d_0\ge0$
such that
$\int p^r A_0(p)\dd\Pi=\gamma_r$. Repeat the correction in
Proposition~\ref{labelprop} with $p^r A_0(p)$ in place of
$\gamma_r p^r/J_r$. It has degree at most $m+1$ and the required
mean and vanishing orders. The corrected coefficient of $\delta$ is
\[
 H_*\gamma_r+(H-H_*)p^r A_0(p)+H p^m z G(p,z)\le H_*\gamma_r
\]
by \eqref{richMajor}. The length-$m$ correction is bounded and
the change in its stratum is at most $2\delta$, giving the same
uniform $O(\delta^2)$ remainder. When the labels are uniform
conditional on $A$, we have $H=H_*$ and $z=0$. On this line the
Bayes bound for the original shift gives the matching lower bound
$\delta H_*\gamma_r$. Letting $\delta\downarrow0$ proves the claim.
\end{proof}

At $B=m\ge3$, Proposition~\ref{marks} gives the ratio of this sharp
coefficient to its binary counterpart as $m^{m-1}/m!$. The ratio
is already $3/2$ at three and $8/3$ at four. By Stirling's formula
its $m$th root tends to $\exp(1)$. The number of cells required
by the construction grows with $m$.

\section{A spectral formula for bounded stopping based on binary marks}
\label{spectral}
Fix a full model with $m\ge3$ and $0<w<1$. We now restrict the
information used for stopping. Every decision, including whether
to stop before $r$, may depend only on the marks and the independent
seed. Recovery still concerns the full observations. Write $C^{[m]}_j$
for the sharp coefficient in this class under $L\le m$, and
$C^{\rm mark}_j$ for the coefficient without a horizon constraint.
On a binary alphabet the latter is the unrestricted coefficient.
Put $\vartheta=\rho/(4a)$ and $\kappa=2/(m+1+c)$.

For a polynomial $f$ let $[f]_{n,i}$ denote its degree-$n$ Bernstein
coefficient, using the basis $B_{n,i}(p)=\binom ni p^i(1-p)^{n-i}$.
For a tuple $y\in\{0,1\}^n$ use $[f]_y=[f]_{n,\sum_i y_i}$.
For each recovery task let $\mathcal L_j$ be the following finite
list of linear functionals on polynomials $f$ of degree at most $r$.
For decomposition take
\[
 -\frac{[f]_x}{1-w},\quad\frac{[f]_y}{w},
 \qquad x\in\{0,1\}^r,\quad y\in\{0,1\}^m .
\]
For extraction take, for all such $y$ and $J\subseteq[m]$,
\[
 \frac{\sum_{i\notin J}[f]_{y_{-i}}}{mw+(1-w)|J|}.
\]
Include the zero functional in both lists. The entries depend only
on the counts of the two marks and the counts deleted by $J$.
For each mark we need consider only the choices that put all or
none of its positions in $J$. Indeed, a ratio of affine functions
with positive denominator on an interval attains its maximum at
an endpoint.

Define the early-stop terms
\[
 E_{\ext}=\frac{r-1+c}{2\vartheta M_{r-1}},\qquad
 E_{\dec}=\frac{2 E_{\ext}}{1-w}.
\]
For $q=0,1$ put $h_q=\lfloor(r-q)/2\rfloor$ and form the symmetric
matrix of polynomials
\[
 P^{(q)}_{ik}(p)=p^{i+k+q}(1-p)^{r-i-k-q},\qquad 0\le i,k\le h_q.
\]
Use entrywise integration and evaluation to define
\[
 T_j=\max_{\substack{q\in\{0,1\}\\\ell\in\mathcal L_j}}
 \lambda_{\max}\left(\ell(P^{(q)}),\,
                         \vartheta\int P^{(q)}\dd\xi\right),
\]
where $\lambda_{\max}(D,G)$ is the largest root of $\det(D-tG)=0$.
The second matrix is positive definite by linear independence
on $(0,1)$. Each integral of $p^i(1-p)^k$ equals
$(\alpha)_i(\alpha)_k/(2\alpha)_{i+k}$.

\begin{theorem}\label{markhorizon}
For either task we have the following exact formula at the imposed
horizon and bounds for arbitrary horizons.
\begin{align*}
 C^{[m]}_j &= \max(E_j,T_j),\\
 C^{[m]}_{\ext}\le C^{\rm mark}_{\ext}
   &\le \max(E_{\ext},T_{\ext}/\kappa),\\
 C^{[m]}_{\dec}\le C^{\rm mark}_{\dec}
   &\le \max\{E_{\dec}, T_{\dec}/\kappa+\Dplus/(w M_m)\}.
\end{align*}
In particular the first line gives lower bounds for every full model
without restrictions on the design.
\end{theorem}
\begin{proof}
\emph{Separating the costs.} First cap the length at $m$. Put
$d=B-\E L$ and $a_l=\PP(L=l)$. The budget guarantees that $d$ is
nonnegative. Its degree is at most $r$ because the decision to take
draw $m$ uses only $r$ observations. Also $[a_l]_{l,i}\ge0$.
Write the two probability deficits as
\[
 R=1-w-a_r=-d+\sum_{l<r}(m-l)a_l,\qquad
 S=w-a_m=d-\sum_{l<r}(r-l)a_l.
\]
The Bernstein coefficients at the respective lengths are exactly
the symmetrized density deficits. By Theorem~\ref{fixed} and
\eqref{exactm}, each failure probability is the maximum of zero and
a finite list of linear forms. For decomposition the forms are
$[R]_x/(1-w),[S]_y/w$. For extraction, expanding the positive parts
over subsets gives
\[
 \frac{m[S]_y+\sum_{i\in J}[R]_{y_{-i}}}{mw+(1-w)|J|}.
\]
Every mark pattern occurs on an interior line. The formulas apply even
when a simulation kernel may also inspect the original observations.
The excess risk is bounded below by
\[
 \vartheta\int\left(d+\sum_{l<r}\frac{(r-l)(m-l)}{l+c}a_l\right)\dd\xi
\]
by Lemma~\ref{remainder}. We can therefore bound each summand
of the linear objectives separately against its own cost.

\emph{Early stops.} For a single term $a_l=B_{l,k}$ write
$A_i=[a_l]_{y_{-i}}$.
These values lie in $[0,1]$ by degree elevation, and
$m[a_l]_y=\sum_i A_i$. The extraction numerator becomes
$\sum_{i\in J}A_i-(r-l)\sum_{i\notin J}A_i\le |J|$.
Thus the objective is at most one. The decomposition objective is
at most $(m-l)/(1-w)$. Both bounds are attained
when the trigger and the tuple consist entirely of ones and $J=[m]$. The beta-binomial mass
$\int B_{l,k}\dd\xi$ is smallest at an endpoint, by successive ratios,
and there equals $M_l$. After division by the cost both maxima
increase with $l$, giving the two $E_j$ at $l=r-1$.

\emph{Unused budget.} The terms involving $d$ reduce exactly to
the lists $\mathcal L_j$.
Every nonnegative $d$ of degree at most $r$ is a sum of
$v^\top P^{(q)}v$. Indeed the even polynomial
$(1+t^2)^r d(t^2/(1+t^2))$ is nonnegative on the real line.
Pair conjugate roots and halve the multiplicities of the real
roots to express this polynomial as the squared modulus of a
complex polynomial of degree at most $r$. Write the modulus squared
as the sum of the squares of the real and imaginary parts. Averaging
at $t,-t$ separates the even and odd parts into distinct squares.
Undoing the substitution gives the two matrices above. Conversely each quadratic form is nonnegative.
The largest quotient by the integrated cost is therefore the
largest generalized eigenvalue, yielding $T_j$.

\emph{Attainment to first order.} We realize each direction by
scaling it by a sufficiently small $\delta>0$. For a $d$ direction,
stop at $r$ with probability
$1-w+\delta[d]_x$ and otherwise at $m$. For an early direction
use the baseline unless the first $l$ marks contain $k$ ones.
On that trigger put probabilities
$\delta,1-w-(m-l)\delta,w+(r-l)\delta$ on $l,r,m$.
These rules are feasible and implement precisely the claimed changes.
For the posterior mean the risk has the form $V_B+\delta g(p)$,
with $\deg g\le m+1$. Indeed, conditional on the triggering
prefix of length at most $r$, the expected squared loss is quadratic
in $p$. By Lemma~\ref{remainder} the beta mean of $g$ equals the
corresponding cost per unit change. As in \eqref{basis}, modifying the estimate
on the length-$m$ stratum by $\delta$ times a function of its count
can add any degree-at-most-$m+1$ polynomial of beta mean zero to
the first variation, since $w>0$. Choose the cost minus $g$.
Only finitely many mark words enter this rule and its correction,
so the remainder is uniformly
$O(\delta^2)$. This proves sharpness.

\emph{Removing the horizon.} Now allow the original rule to run
without a cap and define $d$ using $L\wedge m$. The Bayes bound
still holds with $d$ replaced by $\kappa d$, since each extra draw
on a long path contributes at least $\kappa$ to the remainder.
Truncation can only increase extraction failure. For decomposition,
passing from the truncated rule to the original rule increases
$S$ by $v(p)=\PP(L>m)$, which has nonnegative degree-$m$ Bernstein
coefficients. The budget gives $v\le d$, hence
$[v]_y\le\int d\dd\xi/M_m$. Charging this to the $d$ term and using
$1/(\vartheta\kappa)=\Dplus$ proves the remaining bounds.
\end{proof}

\section{Sharp formulas between two and three}\label{third}
The first interval on which the observation space matters admits an
explicit comparison. We work throughout with full models. For $B>2$
the signs of the two terms in \eqref{root} give
$\sqrt r\le c\le\sqrt m$. We collect the notation used in the proofs.
\begin{align*}
 \Pi&=\Be(c/2,c/2),& \xi&=\Be(\alpha,\alpha),&\alpha&=1+c/2,\\
 \vartheta&=\frac{c}{4(1+c)a},&
 \kappa&=\frac{2}{m+1+c},&\lambda&=1-\kappa,\\
 M_i&=\int p^i\dd\xi(p),&
 Q_{n,j}&=\int p^j(1-p)^{n-j}\dd\xi(p),&
 D_+&=(\vartheta\kappa)^{-1}.
\end{align*}
In particular $Q_{n,j}=(\alpha)_j(\alpha)_{n-j}/(2\alpha)_n$ with rising
factorials. We reserve $\vartheta$ here for the risk scale.

For $2<B<3$ put
\begin{align}
 t&=\frac{c+2}{2(c+3)},& S&=M_2=\frac{1-t}{2},&
 q&=\frac t4,& z&=\frac{2-3t}{4},\label{shortpar}\\
 x&=\sqrt{\frac{c+4}{c+3}},&
 \prc&=\kappa S-\lambda\frac{q S}{z}(x-1)^2,&
 E&=2(1+c).\label{shortprice}
\end{align}
We have $q=Q_{3,2}$ and $z=Q_{3,3}$. Here $t$ in
\eqref{shortpar} denotes a quadrature node, independent of any trial
failure probability. The following small gap will be useful.
\begin{equation}\label{pricegap}
 \kappa S=\frac1{2(c+3)},\qquad
 0.99\,\kappa S<\prc<\kappa S.
\end{equation}
Indeed $x-1=1/((x+1)(c+3))$, and the relative reduction is
$(c+2)^2(x-1)^2/(2(c+6))\le (15/19)^2/(2(37/5)(21/10)^2)<1/100$.

\begin{theorem}[Binary alphabet]\label{binary}
For a binary observation and $2<B<3$,
\[
 \boxed{\displaystyle C_{\ext}=\frac1{w\vartheta\prc},\qquad
 C_{\dec}=\frac1{\vartheta}
 \max\left\{\frac{E}{1-w},\frac{2}{w\prc}\right\}.}
\]
The upper bounds hold without a horizon constraint. Restricting
designs to stop by the fourth draw leaves both suprema unchanged.
\end{theorem}

\begin{theorem}[Full observations]\label{rich}
For every full model and $2<B<3$,
\begin{align}
 C_{\ext}&\le\frac{3}{2w\vartheta\kappa S},\label{richupper}\\
 \frac{E}{(1-w)\vartheta}\le C_{\dec}
 &\le \frac1\vartheta\max\left\{\frac{E}{1-w},
       \frac1w\left(\frac{3}{2\kappa S}+\frac{9}{2\prc}\right)\right\}.
 \label{richdec}
\end{align}
There is equality in \eqref{richupper} if one side supports four
disjoint measurable cells each carrying an admissible law.
For every full model, $C_{\dec}=E/((1-w)\vartheta)$ whenever the first
term in the maximum dominates, in particular for $2.914\le B<3$.
\end{theorem}

At a fixed budget, the cost of recovering the full observations
depends on what the instrument records, even though the estimation
target stays the same. For example, at $B=5/2$ the extraction
coefficient rises from approximately $1945.143344$ for binary
observations to $2891.157595$ under the four-cell condition.
The binary decomposition coefficient is approximately $3890.286687$.
At $B=3$ the signed perturbation used below ceases to be admissible.
Proposition~\ref{marks} and Theorem~\ref{richExt} cover that endpoint.

\section{Two terminal estimates at an arbitrary noninteger budget}\label{gen}
The lower bound in the binary model comes from a construction that
works throughout $m-1<B<m$, $m\ge3$. Its two terminal estimates
are chosen together so that the highest powers of the unknown
probability cancel in the risk.
Put $q=Q_{m,r}$ and $z=M_m$, so that $q+z=M_r$ and
$z/q=(\alpha+r)/\alpha$. In this section $I$ denotes a scalar
integral. Choose a monic polynomial $Q$ of degree $r$, nonnegative
on $[0,1]$, subject to the constraint $I<\kappa q$ below. Define
\begin{align}
 I&=\int(1-p)Q(p)\dd\xi(p),& I&<\kappa q,\label{I}\\
 x&=\sqrt{\frac{q-I}{\lambda q}},&
 y&=1-\frac qz(x-1),& u&=1-y/x,\nonumber\\
 \prc_Q&=\kappa M_r-\frac{\lambda q M_r}{z}(x-1)^2.\label{generalprice}
\end{align}
Since $\lambda>1/2$, we have $1<x<2$, $0<y<1$, $0<u<1$.
Also $0<\prc_Q<\kappa M_r$ since
$\lambda(x-1)^2<1-\lambda$.

\begin{theorem}[A strict improvement for every $r\ge2$]\label{general}
For each such $Q$, every full model satisfies
\[
 C_{\ext}\ge\frac1{w\vartheta\prc_Q},\qquad
 C_{\dec}\ge\frac2{w\vartheta\prc_Q}.
\]
The bounds strictly exceed $D_+/(wM_r)$ and $2D_+/(wM_r)$,
respectively. Thus the construction improves on the single prefix
in \eqref{lowerall}, although richer alphabets may give stronger
bounds. One polynomial satisfying \eqref{I} is
\[
 Q(p)=p^{r-2}(p-v)^2,\qquad v=\frac{\alpha+r-2}{2\alpha+r-1}.
\]
For $r=2$ this gives exactly \eqref{shortprice}.
\end{theorem}
\begin{proof}
Under the probability measure proportional to $p^{r-2}(1-p)\dd\xi$,
the first two moments are $v$ and $v(\alpha+r-1)/(2\alpha+r)$.
For the explicit polynomial this gives
\[
 \frac Iq=\frac{\alpha+1}{(2\alpha+r-1)(\alpha+r-1)}
       <\frac{2}{2\alpha+r}=\kappa.
\]
After clearing denominators the difference of the cross products
is $2a_0^2+5a_0 b_0+6a_0+2b_0^2+8b_0+4$,
where $a_0=\alpha-1$, $b_0=r-2$. For $r=2$ one gets $v=t$,
$q-I=t^2/2$ and $x^2=(c+4)/(c+3)$.

\emph{The stopping rule.} Use the polynomials
\[
 J(p)=p^r-u p^r(1-p),\qquad
 F(p)=J(p)+u(1-p)Q(p).
\]
The leading terms cancel in $F$, so $\deg F\le r$.
Write $F_j$ for its degree-$r$ Bernstein coefficients, using the
basis $\binom rj p^j(1-p)^{r-j}$. The only nonzero degree-$m$
coefficients of $J$ are $[J]_{m,r}=(1-u)/m$ and $[J]_{m,m}=1$.
At length $r$, stop with probability $1-w+\delta F_j$ given $j$
successes. For a hypothetical length-$m$ history with $j$ successes,
the set of seeds that lead to continuation past $m$ has unconditional
mass $\delta [J]_{m,j}$. On that branch
stop at $m+1$. Implement the two decisions using lower and upper
intervals of a single uniform seed. For small positive $\delta$ the intervals are disjoint on
every history, because $0<w<1$ and all coefficients are finite.
The mean is $B-\delta u(1-p)Q(p)\le B$.

At $p=1$ we have $F(1)=J(1)=1$. The probability of reaching $m$
is $w-\delta$, but the probability of stopping at $m$ is $w-2\delta$.
By Section~\ref{necessity} a successful extraction cannot increase
the length.
The decomposition formula of Theorem~\ref{fixed} also
requires enough mass at length $m$. Hence
\begin{equation}\label{fail}
 t_{\ext}(D)\ge\delta/w,\qquad t_{\dec}(D)\ge2\delta/w.
\end{equation}

\emph{The estimates.} Start with $s_{n,j}=(j+c/2)/(n+c)$.
If an extra draw is taken after $m$ with $j$ successes, use
\[
 s_{m,j}+(X_{m+1}-s_{m,j})d_j,\qquad
 d_r=\frac{x}{m+1+c},\quad d_m=\frac{y}{m+1+c},
\]
where $X_i$ denotes the binary mark. These estimates lie in $[0,1]$.
Conditional on the prefix, the change in expected loss relative
to stopping at $m$ with estimate $s=s_{m,j}$ is
\[
 d_j^2\{s^2+p(1-2s)\}-2d_j(s-p)^2 .
\]
Only the coefficient $-2d_j$ of $p^2$ can produce a term of degree
$m+2$ after multiplying by a degree-$m$ word probability.
The terms of that degree cancel because
\[
 (1-u)x p^r(1-p)+y p^m=y p^r.
\]
The earlier change at $r$ has degree at most $r+2$, by the same
conditional calculation. The risk is therefore $V_B+\delta f(p)$
with $\deg f\le m+1$.

\emph{The integrated price.} With posterior means, the cost per unit
$\delta$ under $\Pi$, expressed on the scale of $\vartheta$, is
$\int(F-\lambda J)\dd\xi=\kappa M_r-u(\kappa q-I)$
by the stopped Bayes identity of Lemma~\ref{remainder}. For a prefix
with $j$ successes, the predictive variance of the next mark is
$s_{m,j}(1-s_{m,j})$. The posterior mean uses the update
coefficient $d_0^*=1/(m+1+c)$. For any fixed ordered prefix,
beta integration gives
\[
 \frac{(d_0^*)^2}{\vartheta}s_{m,j}(1-s_{m,j})
 \int p^j(1-p)^{m-j}\dd\Pi=\lambda Q_{m,j}.
\]
Summing over the $m$ possible positions of the single zero cancels
the divisor $m$ in $[J]_{m,r}$. Adding the cost of deviating from
the posterior mean gives
\begin{equation}\label{priceidentity}
 \frac1\vartheta\int f\dd\Pi
 =\kappa M_r-u(\kappa q-I)+
       \lambda\{q(1-u)(x-1)^2+z(y-1)^2\}=\prc_Q .
\end{equation}
To see why these multipliers are optimal, take a feasible mixing
parameter $0\le U\le1$ and multipliers $X,Y$ with $(1-U)X=Y$.
Substitute these quantities into the middle expression and subtract
$\prc_Q$. The difference is exactly
$\lambda\{q(1-U)(X-x)^2+z(Y-y)^2\}$.
This follows by expanding the squares, using
$q-I=\lambda q x^2$ and $zy=z-q(x-1)$. Thus the choice is optimal
within this two-gap family for the fixed monic polynomial.

\emph{Uniform risk.} Add $\delta v_j$ to the estimate on records
stopping at $m$ with $j$ successes. To first order the correction is
\[
 2w\sum_{j=0}^m v_j\binom mj p^j(1-p)^{m-j}(s_{m,j}-p).
\]
These basis functions have $\Pi$-mean zero and distinct orders of
vanishing at zero. They are therefore linearly independent, and a
dimension count shows that they span the required correction
$\vartheta\prc_Q-f$. The length-$m$ weights change
by $O(\delta)$ uniformly over the finitely many words, so the new
risk is at most $V_B+\delta\vartheta\prc_Q+O(\delta^2)$ uniformly in $p$.
Clipping can only reduce the loss. By Theorem~\ref{main}, the
positive failure probabilities imply positive excess risk. We may
therefore combine the risk bound with \eqref{fail} and let $\delta$
tend to zero.
\end{proof}

\subsection{Choosing the best monic slack}
Orthogonality gives an explicit minimizer of $I$ among monic
nonnegative polynomials of degree $r$. Write $r=2k+e$, $e\in\{0,1\}$.
Let $P_k$ be the monic polynomial of degree $k$ orthogonal to
all polynomials of degree below $k$ under $p^e(1-p)\dd\xi$. Then
$Q=p^e P_k^2$ is a minimizer, with value given by
\[
 H_j=(M_{a+b+e}-M_{a+b+e+1})_{0\le a,b<j}.
 \qquad I_{\min}=\det H_{k+1}/\det H_k .
\]
The matrices are positive definite because every nonzero polynomial
has strictly positive squared norm. Eliminating the lower coefficients
of $P_k$ identifies the determinant ratio with its squared norm.

To prove minimality, first observe that $P_k$ has $k$ simple
interior zeros. Otherwise, multiplying it by the linear factors at
its interior sign changes would give a polynomial of one strict sign
almost everywhere. The product of those factors would have degree
below $k$, contradicting orthogonality. Interpolate at the zeros
of $P_k$, adding the origin if $e=1$. The integral against $(1-p)\dd\xi$ agrees with
this interpolation rule through degree $r-1$ because division by $p^eP_k$
leaves a quotient of degree below $k$ whose product with the divisor
integrates to zero. The weights are positive by applying exactness
to the squared cardinal polynomials, of degree at most $r-1$.
Subtracting $p^eP_k^2$ from a competing monic polynomial leaves a
polynomial of degree at most $r-1$ with nonnegative values at the
nodes. This proves minimality. Since $x$ increases as $I$ decreases,
this also minimizes \eqref{generalprice} in this family.

For evaluation without determinants, put $a'=\alpha+e$, $b'=\alpha+1$.
A direct product expression is
\[
 \frac{I_{\min}}q=
 \frac{k!\,(\alpha+1)_k}
      {(\alpha+e+k)_k(2\alpha+e+k)_k}.
\]
Indeed differentiate $p^{a'+k-1}(1-p)^{b'+k-1}$ exactly $k$
times, then divide by $p^{a'-1}(1-p)^{b'-1}$. By the product
rule this is a polynomial with leading coefficient
$(-1)^k(a'+b'+k-1)_k$, obtained by summing the falling-factorial products by
the binomial identity. Integration by parts $k$ times proves
orthogonality, with every boundary term zero since $a',b'>0$.
After normalizing to a monic polynomial, compute its squared norm
by integrating against $p^k$ and repeating the same integration by
parts. The result is
$k!\,(\alpha)_{e+k}(\alpha)_{1+k}/
 ((2\alpha)_{r+1}(2\alpha+e+k)_k)$ under the indicated weight.
Division by $q$ gives the formula.

\section{An endpoint inequality without a fixed horizon}\label{endpoint}
We now prove the upper bounds for $2<B<3$. Throughout
Sections~\ref{endpoint}--\ref{proofrich} we use the notation of
\eqref{shortpar}--\eqref{shortprice}. The key step is to bound
the unused budget at each endpoint after truncation, even when the
original rule may continue indefinitely.

On an arbitrary binary line
$P_p=(1-p)Q_0+pQ_1$ with the endpoints on opposite sides,
let $D(p)=B-\E_{P_p}(L\wedge3)$. Context distinguishes this
quadratic from the design. Put $a_i(p)=\PP_{P_p}(L=i)$ and
$v_n(p)=\PP_{P_p}(L>n)$. Each $v_n$ is an integral of a fixed
nonnegative function of $n$ observations and the seed. In particular
$D\ge0$ and
\begin{equation}\label{continuation}
  \sum_{n\ge3}v_n(p)\le D(p).
\end{equation}
Conditional on a word of marks, the observations have a known joint
law independent of $p$. Thus a binary policy can generate the full
observations as part of its randomization. Take two independent tapes
with the endpoint laws, independent of the seed and marks. At time
$i$ use the $i$th entry of the tape selected by the mark. This
construction also works for unbounded stopping rules. Reversing orientation replaces
the estimate by its complement and preserves squared loss. Put $R=\ep_D/\vartheta$ and set
\[
 A_0=\int\left(\frac{6a_0}c+\frac{2a_1}{1+c}\right)\dd\xi.
\]
The Bayes inequality in \eqref{bayesineq} gives
\begin{equation}\label{abel}
 R\ge A_0+\int D\dd\xi-
    \sum_{n\ge3}g_n\int v_n\dd\xi,\qquad
 g_n=\frac{(2+c)(3+c)}{(n+c)(n+1+c)} .
\end{equation}
Indeed truncation at three incurs the cost $D$ plus the two early
terms. The decrease in this cost per subsequent draw at $n$ is
$g_n$, by differencing $a/(n+c)$. The nonnegative series is bounded
by the integrated budget. In particular $g_3=\lambda$ gives
\begin{equation}\label{simple}
 R\ge A_0+\kappa\int D\dd\xi .
\end{equation}

\begin{lemma}[Endpoint price]\label{endpointlemma}
For either endpoint of every such line,
\[
 R\ge A_0+\prc D(1),\qquad R\ge A_0+\prc D(0).
\]
\end{lemma}
\begin{proof}
By symmetry it suffices to prove the first assertion. The proof uses
two measures. A prior $\pi$ prices the gain from observing more data,
while a nonnegative measure $\nu$ prices the additional draws.
Take $\pi$ supported on the six nodes
\[
 0,\quad 7/100,\quad 34/100,\quad 73/100,\quad 80/100,\quad 1 .
\]
The masses are uniquely determined by matching the moments of $\Pi$
through degree four and prescribing
\[
 \int p^5\dd\pi=M_5^\Pi+\frac{c\,H}{4(1+c)(3+c)},\qquad
 M_5^\Pi=\int p^5\dd\Pi,\quad H=q(1-x).
\]
They are positive by the certificate in Section~\ref{cert}.
Set
\[
 \nu=W\delta_t+Z\delta_1,\qquad
 W=\frac1{2(1-t)},\qquad Z=1-\prc-W .
\]
Both masses are positive. Direct calculation shows that this measure
agrees with $\xi-\prc\delta_1$ on polynomials of degree at most two.
The total charge available for additional draws is therefore
$\int D\dd\nu=\int D\dd\xi-\prc D(1)$.

For the design truncated at three, the posterior means under $\pi$
are $s_{n,j}$ for $n\le3$. Its integrated minimum risk is the same
as under $\Pi$. To see this, write the risk as the prior second
moment minus the mean square of the posterior mean. The word
masses through length three and all these posterior means agree
under the two priors. The excess over $V_B$ for that truncated design
is exactly $\vartheta(A_0+\int D\dd\xi)$.

It remains to prove that the expected reduction in Bayes risk
from all further observations, divided by $\vartheta$, is at most
$\sum_{n\ge3}\int v_n\dd\nu$. For a particular ordered word with
$n$ draws and $j$ ones put
\[
 R_{n,j}=\min_b\sum_i \frac{\pi_i}{\vartheta}
   p_i^j(1-p_i)^{n-j}(p_i-b)^2,\qquad
 C_{n,j}=\int p^j(1-p)^{n-j}\dd\nu.
\]
Both quantities include the weight of the word. Thus the two child
values add directly, and the cost of another draw is $C_{n,j}$.
To bound risk plus sampling cost from below, give the policy perfect
information for free at depth $N=24$. Backward induction gives
\begin{equation}\label{bell}
 V_{N,j}=0,\qquad
 V_{n,j}=\min\{R_{n,j},C_{n,j}+V_{n+1,j}+V_{n+1,j+1}\}.
\end{equation}
Randomization only averages the costs of the two decisions. Since
all costs beyond depth $N$ are nonnegative, the recursion gives a
lower bound for every policy, including those that continue beyond
that depth. The design itself has no horizon constraint.

Section~\ref{cert} proves that stopping is optimal in
\eqref{bell} at $(3,0),(3,1),(4,2),(4,3),(4,4)$.
For each of the two remaining counts at time three, both children
are stopping nodes. We need only compare stopping with taking one draw. Put $q_j=Q_{3,j}$. The posterior mean
after this draw is $s_{3,j}+(X_4-s_{3,j})d_j$, where
\[
 d_j=\frac{1+(-1)^{3-j}H/q_j}{4+c}.
\]
Indeed the posterior covariance of $p$ and $X_4$ is the posterior
variance of $p$. Its numerator changes by the signed fifth-moment
shift, while its denominator and the predictive mean are fixed.
Dividing by $s_{3,j}(1-s_{3,j})$ gives the stated gap by the beta
identity preceding \eqref{priceidentity}. Explicitly, if
$A_j=\int p^j(1-p)^{3-j}\dd\Pi$ for $j=2,3$, then
\[
 A_j s_{3,j}(1-s_{3,j})=\frac{c(4+c)q_j}{4(1+c)(3+c)}.
\]
Dividing the signed moment shift by this expression gives
$(-1)^{3-j}H/((4+c)q_j)$. Thus the reduction
$R_{3,j}-R_{4,j}-R_{4,j+1}$ is
$\lambda q_j(1+(-1)^{3-j}H/q_j)^2$. At $j=2$ this is
$\lambda q x^2=t^2/2=C_{3,2}$. At $j=3$ it is
$\lambda(z+H)^2/z=S-\prc-t^2/2=C_{3,3}$.
The last equality follows by \eqref{shortprice} or
\eqref{priceidentity}. Thus stopping is optimal in \eqref{bell}
at all four time-three nodes.

Integrating the resulting inequality over the randomization and
the histories reaching three gives the desired bound on the gain.
Equation~\eqref{continuation} and the moment identity for $\nu$ give the
first conclusion. Reversing the roles of the two marks proves the
second.
\end{proof}

\subsection{Certificate for the endpoint comparison}\label{cert}
The script \texttt{certificate.py} verifies the inequalities in
Lemma~\ref{endpointlemma} using the following finite calculation
in exact rational arithmetic. Regard $x$ as an indeterminate,
put $c=1/(x^2-1)-3$, and use the closed interval
$[1100/1000,1108/1000]$. It contains the entire range in
\eqref{shortprice}, by squaring and using $7/5<c<7/4$. We have
$2t=2-x^2$.
Let $d$ be the least common polynomial denominator up to a positive
constant of the six reduced rational functions $\pi_i/\vartheta$ and
$W,Z$, with sign chosen for positivity at the left endpoint.
Parametrize the interval for $x$ by an increasing affine function
of $s\in[0,1]$. Form
\[
 d\pi_i/\vartheta,\qquad dC_{n,j}=dWt^j(1-t)^{n-j}
       +\ind_{\{j=n\}}dZ\quad(3\le n<24).
\]
Use their common maximum degree $K=54$. For any polynomial
$P(s)=\sum_l a_ls^l$ of degree at most $K$ take the entries
\[
 [P]_k=\sum_{l\le k}a_l\binom kl/\binom Kl,\qquad 0\le k\le K .
\]
These are its degree-$K$ Bernstein coefficients by the binomial
theorem. Positive entries certify strict positivity. The code also
checks positivity of $d,W,Z,\prc$ and of the six masses using
the numerator and denominator separately.

For each $k$, evaluate \eqref{bell} on the six nonnegative numbers
$[d\pi_i/\vartheta]_k$ and the nonnegative sampling charges $[dC_{n,j}]_k$.
Stop loss is computed exactly as $m_2-m_1^2/m_0$ from the unnormalized
word moments. The value at every node is an infimum of linear costs
and is positively homogeneous and superadditive in all these numbers.
Equivalently this follows by induction from
$\min(a+c,b+d)\ge\min(a,b)+\min(c,d)$.
Thus the value of continuing at an actual $s$, after multiplication
by $d$, is at least the Bernstein average of the values of continuing
in the coefficient calculations. To bound the actual stopping cost
from above, we use a \emph{common} estimate across coefficients
at each node. For each coefficient we subtract the cost of stopping
with this estimate from the continuation cost and divide the
difference by $[d]_k>0$. The last column gives a lower bound valid
for every coefficient, rounded down after scaling by $10^6$.
\begin{center}
\begin{tabular}{ccc}
\toprule
$(n,j)$ & Estimate & Lower bound in millionths\\
\midrule
$(3,0)$ & $185/1000$ & 8856\\
$(3,1)$ & $39/100$ & 67040\\
$(4,2)$ & $49/100$ & 19135\\
$(4,3)$ & $69/100$ & 4883\\
$(4,4)$ & $84/100$ & 9759\\
\bottomrule
\end{tabular}
\end{center}
The weighted fixed stop cost is linear in the six masses. Hence
the inequalities transfer to all $s$. The auxiliary boundary at
depth 24 applies only to the lower bound on future costs.

\section{Recovering pairs and triples in the binary model}\label{proofbin}
For $2<B<3$ the reference experiment uses only lengths two and
three. We first control the deficit at length two. The argument
applies to every full model and will also serve in the next section.
\begin{lemma}[Length two]\label{earlythird}
In every full model the symmetric density in \eqref{bl} satisfies
$1-w-b_2\le E\ep_D/\vartheta$, pointwise for all laws and
$\mu^{\otimes2}$-almost everywhere for densities.
\end{lemma}
\begin{proof}
Write
$D(P)=B-\E_P(L\wedge3)$, with symmetric order-two kernel $d$,
and write $d(Q,H)=\int d\dd(Q\otimes H)$. Thus $D(P)=d(P,P)$.
Let $v_n(P)=\PP_P(L>n)$ and $a_l(P)=\PP_P(L=l)$.
Use the decomposition of the Bayes cost in Lemma~\ref{remainder},
\[
 F=\frac{6a_0}{c}+\frac{2a_1}{1+c}+J,\qquad
 J=B-\E L+\E\left[\ind_{\{L>3\}}\frac{(L-3)(L-2)}{L+c}\right].
\]
If $a_1(P)=\int u\dd P$, the length-two density deficit integrated
against $Q\otimes H$ is
\[
 3a_0+\int u\dd Q+\int u\dd H-d(Q,H).
\]
Take $Q,H$ each supported on one side. If they lie on the same
side, average over the two lines joining them to a common law on
the opposite side. Otherwise use the line joining $Q,H$ directly.
In either case, integrating the two early terms of $F$ against
$\xi$ and multiplying by $2(1+c)$ pays for the first three terms
of this deficit. It remains to show that the same multiple of
the integral of $J$ dominates $-d(Q,H)$. We may assume this last
quantity is positive.

\emph{Same side.}
Use $U(p)$, the average over $U=Q,H$, and the midpoint $M=(Q+H)/2$
as in Section~\ref{two}. Write $R_l=\sum_{3\le n<l}2^{1-n}$.
By \eqref{scalar} and the nonnegative unused budget,
\[
 J\ge\frac4{4+c}(D-2\E R_L).
\]
Expanding according to the positions drawn from $U$ on the chosen
side gives
\[
 2^{2-n}\bd{v_n(U(p))}
 \le v_n(M(p))+2^{1-n}p^n\bd{v_n(U)} .
\]
Indeed with $j$ such positions the mixture retains at least
$2^{1-j}$ of the average for $j\ge1$, and retains everything for
$j=0$. Only $j=n$ requires the last term. At $p=1$ we also have
$2^{1-n}\bd{v_n(U)}\le v_n(M)$. Sum and integrate, using
$\sum_{n\ge3}v_n(P)\le D(P)$ and $M_n\le M_2$. This gives
\[
 2\int\bd{\E_{U(p)}R_L}\dd\xi
 \le\int D(M(p))\dd\xi+M_2 D(M).
\]
Now $\bd{D(U(p))}-D(M(p))=p^2(\bd{D(U)}-D(M))$ by bilinearity,
and $\bd{D(U)}-2D(M)=-d(Q,H)$. Thus
\[
 \int\bd{J(U(p))}\dd\xi\ge
 \frac{4M_2}{4+c}(-d(Q,H))=\frac{-d(Q,H)}{3+c}.
\]

\emph{Opposite sides.}
Write $P_p=(1-p)Q+pH$, reversing orientation if necessary.
For $n\ge3$ use
\[
 k_n=\frac{4M_2}{2^nM_n},\qquad S_l=\sum_{3\le n<l}k_n .
\]
For integers $l\ge4$ we claim
\[
 \frac{(l-3)(l-2)}{l+c}\ge\frac{11}{12}(l-3-S_l).
\]
Indeed $M_2/M_n=\prod_{j=2}^{n-1}(2\alpha+j)/(\alpha+j)$
is increasing in $\alpha$. At $\alpha=17/10$ lower bounds
for $S_l$ at $l=4,\ldots,9$ are respectively
$0.72,1.22,1.54,1.75,1.87,1.90$ by multiplication.
Substitution at $c=7/4$ proves the first five cases.
Thereafter using $S_l\ge19/10$ and clearing $12(l+7/4)$
gives $l^2-507l/20+6653/40>0$ by its negative discriminant.

By log-convexity of the beta moments, the probability of any word
of length $n$ integrates to at most $M_n$. At the midpoint each
such word has probability $2^{-n}$. Therefore
\[
 \int\E_{P_p} S_L\dd\xi
 =\sum_{n\ge3} k_n\int v_n(P_p)\dd\xi
 \le 4M_2 D(P_{1/2}).
\]
All sums above have nonnegative terms. By the scalar inequality
$J\ge(11/12)(D-\E S_L)$. Expanding the quadratic $D$ yields
\[
 \int J(P_p)\dd\xi\ge
 \tfrac{11}{12}\bigg(\int D(P_p)\dd\xi-4M_2 D(P_{1/2})\bigg)
 =\frac{11(-d(Q,H))}{12(3+c)}.
\]
This suffices since $22(1+c)\ge12(3+c)$ for $c\ge7/5$.
Both cases now give a product deficit at most
$2(1+c)\ep_D/\vartheta$. The point or rectangle argument of
Section~\ref{recovery} gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{binary}]
Write $d_{ij}=d_{ji}$ for the symmetric degree-two kernel of $D$,
with $i,j\in\{0,1\}$. Write $a_1(i)$ for the seed probability of
stopping at one on hypothetical first mark $i$. Set $h_{ij}=2a_0+(a_1(i)+a_1(j))/2$
and $h_0=a_0$. A pure law is an admissible law supported on one
side of the event. For pure laws the same symbols will denote
the corresponding kernel integrals under products of those laws. Let a bar denote
the average over the three ways to delete a position from a triple.
Let $v$ denote the symmetrized probability of continuing past three
on that triple. Differencing the truncated expectations gives
\begin{equation}\label{rows}
 b_2=1-w+d-2h+h_0,\qquad b_3=w-\bd{d-h}-v .
\end{equation}
After uniform shuffling and averaging over the seed, these are
the densities relative to an independent sample of the same length.
The two recovery tasks use these identities in different ways.
\begin{enumerate}
\item For extraction, first truncate at three. It suffices that
$\bd{\max(d,h)}\le w f$ on every triple to guarantee failure
at most $f$, $0\le f\le1$. Indeed the time-three density after
truncation is $w-\bd{d-h}$. Reserve $(1-f)w$ for the full triple,
then allocate one third of each missing positive density
$[(1-f)(1-w)-b_2]_+$ to its deleted pair.
Substituting \eqref{rows}, the charge for each deletion is
\[
 d-h+[2h-h_0-d-(1-w)f]_+
 =\max\{d-h,h-h_0-(1-w)f\}\le\max\{d,h\}.
\]
Average over deletions. This is the construction of \eqref{exactm}.
\item For decomposition bound the two density deficits in
\eqref{rows} by $(1-w)f$ and $wf$, respectively. The common density
formula of Theorem~\ref{fixed} then applies. At length two
Lemma~\ref{earlythird} proves the bound $E R$ on the positive
deficit $[1-w-b_2]_+$ in all full models. The early shift at lengths
$1,2,3$ of \eqref{lowerlow} attains the corresponding
limiting ratio $E/((1-w)\vartheta)$.
\end{enumerate}
Any upper bound on failure greater than one holds trivially.

For the binary observation, $d_{ii}\le R/\prc$ by
Lemma~\ref{endpointlemma}. Since the two diagonal entries are nonnegative,
\eqref{simple} gives $d_{01}\le R/(\kappa t)$.
Also $h_{ij}\le(1+c)R$ by the early terms in $A_0$.
Here $t\ge3/8$, $S=(1-t)/2\le5t/6$,
and $1+c<1/(\kappa S)$. Thus $\max(d,h)\le R/\prc$,
proving the extraction upper bound.

For decomposition, a pure triple has $v\le d_{ii}$ by
\eqref{continuation}, so the diagonal bound controls both terms
of the deficit. For a mixed triple the three permutations together
have probability $3Q_{3,2}=3t/4$ under $\xi$, whichever mark is
repeated.
Equations \eqref{simple} and \eqref{continuation} show
$v\le4R/(3\kappa t)$. Averaging the one diagonal and two
off-diagonal entries of this mixed triple gives
\[
 \bd d+v\le \frac{R}{3\prc}+\frac{2R}{\kappa t}
 \le\frac{2R}{\prc}.
\]
This proves both upper bounds. Theorem~\ref{general} and the early
shift give all matching lower bounds.
\end{proof}

\section{Recovering pairs and triples in full models}\label{proofrich}
With distinguishable observations, even a triple of identical
marks may represent three different laws. We need a joint bound
on the three pairwise deficits that arise by deleting one entry.
For pure laws $Q_1,Q_2,Q_3$ on one side let $U$ be their uniform
average and $O$ a common law on the opposite side. Orient the marks
so that the three laws are on side one. Write $D_U(p)=D((1-p)O+pU)$, with
$D(P)=B-\E_P(L\wedge3)$, and use the analogous notation $D_i(p)$.
Put $d_{ij}=d(Q_i,Q_j)$, the symmetric two-coordinate kernel
integrated under $Q_i\otimes Q_j$,
$\bar d=(d_{12}+d_{13}+d_{23})/3$, and $e=\sum_i d_{ii}/3$.
Then $D_U(1)=2\bar d/3+e/3$. Each $D_i$ and $D_U$ is nonnegative.

\begin{lemma}\label{threepure}
For three laws on one side,
$\bar d\le3R/(2\kappa S)$.
\end{lemma}
\begin{proof}
Let $b=\kappa S/3$, $u_0=3/7$ and construct a positive measure $\sigma$
with moments through degree three
\[
 1-2b-b/u_0^2,\quad 1/2-2b-b/u_0,\quad
 \lambda S,\quad\lambda z .
\]
To construct it, start with $\xi/8$, add four atoms at
$1/3,3/8,17/20,9/10$ and solve the four linear moment equations
for their masses.
The resulting measure satisfies
\begin{equation}\label{charge}
 \int p^j(1-p)^{n-j}\dd\sigma\ge g_n Q_{n,j}
 \qquad(n\ge3,\ 0\le j\le n).
\end{equation}
Only finitely many cases require calculation. If $T_n$ denotes
the specified moment for
$n=0,1,2,3$, the masses are the inverse Vandermonde matrix applied
to $(T_n-M_n/8)_{n=0}^3$. For $3\le n\le9$ use
$Q_{n,j}=(\alpha)_j(\alpha)_{n-j}/(2\alpha)_n$ in \eqref{charge},
subtract the right side and cancel rational functions of $c$.
For $(3,2)$ and $(3,3)$ the differences vanish identically.
For every remaining difference and each of the four masses,
the numerator and denominator have Bernstein coefficients of the
same strict sign on $[7/5,7/4]$, each taken in its own degree.
The script \texttt{rich\_cert.py} performs these rational checks.
For $n\ge10$, $g_n\le g_{10}<1/8$, which proves the remaining
inequalities from the continuous component.

By the second-degree moment equations and bilinearity,
\begin{equation}\label{split}
 \int D_U\dd\sigma+\frac b{u_0^2}\frac13\sum_i D_i(u_0)
   =\int D_U\dd\xi-2b\bar d .
\end{equation}
Indeed the three coefficients of $D_U$ in the power basis are
$a'$, $2(f-a')$ and $a'-2f+D_U(1)$, where $a'=D(O)$ and
$f=d(O,U)$. In the averaged $D_i$, only $D_U(1)$ changes,
to $e$. Substitution leaves the adjustment
$-3b D_U(1)+be=-2b\bar d$.
On the line through $U$, each $v_n$ is a sum of ordered word
probabilities with nonnegative coefficients. Therefore
\[
 \sum_{n\ge3}g_n\int v_n\dd\xi
 \le\sum_{n\ge3}\int v_n\dd\sigma
 \le\int D_U\dd\sigma\le\int D_U\dd\xi-2b\bar d .
\]
Substituting into \eqref{abel} and dropping the nonnegative early
terms proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rich}]
For two laws on the same side, apply the endpoint lemma to their
equal mixture and drop the nonnegative diagonal terms to obtain
$d_{ij}\le2R/\prc$. For laws on opposite sides the line joining
them gives $d_{ij}\le R/(\kappa t)$. In either case, applying the
early-term bound to each law separately gives $h_{ij}\le(1+c)R$.

First consider three laws on one side. If all $d_{ij}\ge h_{ij}$
the preceding lemma suffices for the extraction criterion. Otherwise
\[
 \bd{\max(d,h)}
 \le R\frac{4/\prc+1+c}{3}<\frac{3R}{2\kappa S}
\]
for $R>0$, by \eqref{pricegap} and
$(1+c)\kappa S=(1+c)/(2(3+c))<1/3$.
For laws on both sides the corresponding bound is
$R(2/\prc+2/(\kappa t))/3\le3R/(2\kappa S)$,
since $S/t\le5/6$. Zero excess gives zero failure.

For the decomposition deficit at length three, the extraction
bound already controls $\bar d$. It remains to bound the probability
of continuing. When all three laws lie on one side, averaging over
their equal mixture gives $2v/9\le v_3(U)\le D_U(1)\le R/\prc$.
Indeed the six assignments of distinct indices have total mass $6/27$, whether or not
some of the laws coincide. With two laws on one side and the third
on the other, average the first two equally and take the joining
line. The six permutations have total integrated probability
$6Q_{3,2}/4=3t/8$. Thus $v\le8R/(3\kappa t)\le9R/(2\prc)$.
This proves the required bound at length three on products of
pure laws.

In the model of all laws, take point masses. In the density model,
average over products of cells from finite partitions refining the
event. Choose a sequence of such partitions for which the cell
averages of all the two- and three-coordinate kernels converge in
product $L^1$ to the respective kernels.
Finite sums of measurable rectangle indicators are dense, and
averaging contracts $L^1$. The bounds just proved hold for the
averages on each positive cell product. Lifting by coordinate
deletion preserves the $L^1$ norm, and the maximum is Lipschitz.
The bounds therefore persist almost everywhere. Passing to the limit in this order avoids interchanging
the maximum and the integral.

For the extraction lower bound apply Theorem~\ref{richExt} with
$m=3$, whose cell multiplier is $3^2/3!=3/2$.
For length two use the same bounds as in the binary proof.
To check the interval in the statement, divide the numerator of the
second term in \eqref{richdec} by $E$. The ratio is at most
$(3+9/0.99)(3+c)/(2(1+c))$. For $w\ge457/500$ one has
$c>5/3$ by substitution in the root equation, since the weighted sum at
$5/3$ is at most $(43/500)(7/121)-(457/500)(2/196)<0$.
Hence the ratio is at most $(3+9/0.99)\cdot7/8<457/43\le w/(1-w)$.
\end{proof}

\section{When the budget alone determines the extraction coefficient}\label{separate}
\begin{proof}[Proof of Theorem~\ref{allsep}]
Theorem~\ref{short} establishes universality for $B\le2$. To prove
that it fails at every larger budget, we compare the binary
coefficient with a single lower bound for sufficiently rich models.
Write $H=m!/m^{m-1}$ and $J_*=D_+/(wM_r H)$ for $B>2$.
By Theorem~\ref{richExt}, $J_*$ is a lower bound whenever one
side supports $m+1$ disjoint admissible cells. We have
$H=\prod_{i=2}^{m-1}(i/m)<1$. At integers the binary coefficient is
$H J_*$ by Proposition~\ref{marks}, and on $(2,3)$ its ratio to
$J_*$ is $2\kappa S/(3\prc)<1$ by \eqref{pricegap}.

Only noninteger budgets with $m\ge4$ remain. For these budgets we
can separate the models without computing either coefficient exactly.
Write $[f]_j$ for the degree-$r$ Bernstein coefficient of $f$,
including the binomial factor in the basis. Put
\[
 T_r=\max_{0\le j\le r}\sup_{f\ge0,\ f\ne0,\ \deg f\le r}
               \frac{[f]_j}{\int f\dd\xi}.
\]
In the binary model Theorem~\ref{markhorizon} gives
\[
 C_{\ext}\le\max\left\{\frac{r-1+c}{2\vartheta M_{r-1}},
                      \frac{D_+ T_r}{w}\right\}.
\]
Indeed, each extraction functional has at most $m$ terms in its
numerator and a denominator of at least $mw$. The ratio of the
first term to $J_*$ is $wH(M_r/M_{r-1})(r-1+c)/(m+1+c)<1$.
For the second term it suffices to prove $HM_r T_r<1$ uniformly
for $\sqrt{m-1}\le c\le\sqrt m$.

\emph{Large degrees.} One has $|[f]_j|\le2^r\|f\|_\infty$ on $[0,1]$.
Interpolate at the $r+1$ extrema of the shifted Chebyshev polynomial
$\cos(r\arccos(2p-1))$. In each Lagrange numerator replace $p-u$
by $(1-u)p-u(1-p)$. The coefficient of $p^j(1-p)^{r-j}$ has sign
$(-1)^{r-j}$ or vanishes. The denominators alternate in sign, so the alternating
extremal values maximize the absolute coefficient among polynomials
of unit norm. Expanding the real part of
$(\sqrt p+\mathrm i\sqrt{1-p})^{2r}$ gives magnitude
$\binom{2r}{2j}/\binom rj$. This ratio is maximal at a middle
index by successive ratios. There it is at most $2^r$ by convolution,
bounding one binomial factor by its maximum.
Consequently $T_r\le2^r\mathcal N_r$ by Appendix~\ref{poly}.

Write $M_r(v)=(v)_r/(2v)_r$. This is decreasing for $r\ge2$,
so $M_r\le1/m$. The factor $\mathcal N_r$ of \eqref{nik} is increasing
in $\alpha$, since for $r=2k$ its numerator is
$2(\alpha+k)(2\alpha+1)_{k-1}$. For $m\ge400$, put
$b=\lceil\sqrt m\rceil+2$ and $k=\lfloor r/2\rfloor$.
For $r=2k+e$, $e\in\{0,1\}$, use
$2\alpha+e-1\le b$ and $1+k/\alpha\le m$ in the rising factorials.
Both parities give
\[
 \mathcal N_r\le m\binom{k+b}{b}
 \le m\{\mathrm e(1+k/b)\}^b
 \le m(\mathrm e\sqrt m)^{\sqrt m+3}.
\]
Here the binomial bound follows from $b!\ge(b/\mathrm e)^b$.
Using $m!\le\mathrm e m(m/\mathrm e)^m$ by integration of $\log x$
and $\log2<0.7$, we obtain
\[
 \log(H M_r 2^r\mathcal N_r)\le
 1+2\log m-0.3m+(\sqrt m+3)(1+\tfrac12\log m)<0 .
\]
At $400$ the claim follows from $\log400<6$. After division by
$m$, each positive summand decreases thereafter.

\emph{The finite check.} For $4\le m<400$ use rational endpoints
\[
 a_-=1+\frac{\lfloor100\sqrt r\rfloor}{200},\qquad
 a_+=1+\frac{1+\lfloor100\sqrt m\rfloor}{200}
\]
bracketing $\alpha$. For $50\le m<400$ the direct bound
$H M_r(a_-)2^r\mathcal N_r(a_+)$ suffices. The argument denotes
the shape $\alpha$, so $c=2a_+-2$ in \eqref{nik}.

The smaller degrees require a finer estimate. For $4\le m<50$
let $Z_v=\int_0^1[4p(1-p)]^{v-1}\dd p$.
The inequality $x^u\ge1-u(x^{-1}-1)$ for $0<x\le1$ and $u\ge0$
gives
\[
 Z_{a_+}/Z_{a_-}\ge z_0=1-\frac{a_+-a_-}{2(a_--1)}>0 ,
\]
by the beta integral. The ratio of the density of $\xi$ to
that of the symmetric beta law of shape $a_+$ equals
$Z_{a_+}[4p(1-p)]^{\alpha-a_+}/Z_\alpha\ge Z_{a_+}/Z_{a_-}$
on the open interval.

Use the square representation of Section~\ref{spectral}. For each
$q=0,1$ take $0\le i,l\le\lfloor(r-q)/2\rfloor$ and form
\[
 G_{il}=\frac{(a_+)_{i+l+q}(a_+)_{r-i-l-q}}{(2a_+)_r},
 \qquad R_i=\frac{1+\lfloor10^{10}\sqrt{(G^{-1})_{ii}}\rfloor}{10^{10}} .
\]
For a single square with coefficient vector $v$ the integral at
shape $a_+$ is $v^\top Gv$, and $|v_i|\le R_i\sqrt{v^\top Gv}$
by Cauchy--Schwarz. The Bernstein coefficient of a square is
$\sum_{i+l+q=j}v_i v_l/\binom rj$. Summing over the squares gives
\[
 H M_r T_r\le \frac{H M_r(a_-)}{z_0}
    \max_{\substack{q=0,1\\0\le j\le r}}\frac{\sum_{i+l+q=j}R_iR_l}{\binom rj}.
\]
The script \texttt{separation.py} checks that the upper bounds
are below $0.876125$ for $4\le m<50$ and below $0.411930$ for
$50\le m<400$. It uses rational elimination with positive pivots
and integer square roots, so no eigenvalue tolerance enters the
comparison. Together with the large-degree estimate, these bounds
complete the separation.
\end{proof}

\section{Recovery in restricted models}\label{limits}

At optimality the line condition determines the joint law of the
sample size and the number of positive marks. On any one line we can
regenerate the observations from this pair, but the kernel may
depend on the endpoints. When can every optimal design recover the
reference from its full record by a kernel common to all laws?
On a finite alphabet the answer is a rank condition.

\begin{theorem}[A finite model criterion]\label{rank}
Suppose that the observation space is finite with all subsets
measurable, that the model is convex and satisfies the line condition,
and that $B>1$ is noninteger. Discard points that have probability
zero under every law. Merge points whose probability functions on
$\cP$ are positive constant multiples of each other. Write
$q(P)\in\mathbb R^d$ for the vector of class probabilities.
The following conditions are equivalent.
\begin{enumerate}
\item Every optimal design is equivalent to $D_*$.
\item Every optimal design admits extraction with probability one.
\item The vectors $q(P)$ span $\mathbb R^d$.
\end{enumerate}
Condition 3 also gives a linear bound on the probability of failure
in decomposition, with a constant that may depend on the model.
\end{theorem}
\begin{proof}
The endpoint laws ensure that each class lies on one side of $A$.
Within each class the conditional law is known. We may therefore
average the stopping indicator over the seed and the conditional
draws before symmetrizing the sequence of classes. To restore the
observations, their order and the seed, weight the joint law of a
uniform permutation, the conditional draws and the seed by the same
indicator and normalize as in Lemma~\ref{shuffle}.

Under condition 3 choose $d$ laws whose class probabilities form
the rows of an invertible matrix $M$. Convexity allows us to apply
polarization \eqref{polar} at each occupied length. The integral of
the centered symmetric weight against any product of these rows is
bounded in absolute value by $A_l e_D$. Inverting in each coordinate
bounds each entry in absolute value by $\|M^{-1}\|_\infty^l A_l e_D$,
where the matrix norm is the maximum absolute row sum. Thinning the
class records and restoring their values as above gives the linear
bound and hence condition 1. Condition 1 implies condition 2.

If condition 3 fails, a perturbation of the stopping rule preserves
optimality but can preclude extraction with probability one. Choose $h\ne0$ with
$h\cdot q(P)=0$ throughout the model. After $r\ge1$ draws take
one more with probability $w+\delta h_i$ if the first draw falls
in class $i$. Either sign of a sufficiently small $\delta$ is feasible.
The length law remains $\omega$, so both designs are optimal.

By convexity choose $P$ with all $a_i=q_i(P)>0$. Choose $Q$ so that
the numbers $v_i=q_i(Q)/a_i-1$ are pairwise distinct. Each forbidden
equality defines a proper hyperplane in the affine hull of the class
probability vectors, because we merged proportional columns. Finitely
many such hyperplanes cannot cover the relative interior of this
convex set.

For $P_t=(1-t)P+tQ$, put $F_0(t)=\sum_i h_i a_i\sqrt{1+tv_i}$.
If this function vanished throughout $0<t<1$, its derivatives of
orders $0,\ldots,d-1$ at zero would yield a nonsingular Vandermonde
system annihilating $(h_i a_i)_i$. Choose $t$ with $F_0(t)\ne0$.
The Hellinger affinity for one observation is
$b=\sum_i a_i\sqrt{1+tv_i}\in(0,1)$.
For an experiment $G$ let $\mathcal A_G$ denote the affinity between
its laws under $P,P_t$, obtained by integrating the geometric mean of
their densities with respect to their sum. Integrating over the seed
and the classes gives
\[
 \mathcal A_D-\mathcal A_{D_*}=\delta b^{r-1}(b-1)F_0(t).
\]
Indeed, the remaining $r-1$ draws contribute $b^{r-1}$, and taking
the extra draw replaces a factor of one by $b$. Choose the sign of
the perturbation to make the difference positive. Applying
Cauchy--Schwarz at each target atom and summing shows that a kernel
cannot decrease affinity. Hence no kernel from $D$ to $D_*$ exists,
contradicting condition 2.
\end{proof}

\begin{example}
Take three labels on the event side with conditional probabilities
$(u,1/2,1/2-u)$, $0\le u\le1/2$, and a single label outside the event.
Allow every event probability. The model is convex, since whenever a
mixture gives positive mass to the event, its new $u$ is the mean
weighted by the contributions to that mass. No two of the three
columns are proportional, yet the first and third sum to the second.
In the stated order the perturbation vector is $(1,-1,1,0)$.
\end{example}

The restriction on the budget has a simple explanation. At an integer
budget the optimal length is deterministic. For $B<1$ the choice
between zero and one draw precedes the first observation. In either
case we can recover the reference and restore the seed without any
rank assumption.

\section{A characterization for dominated convex models}\label{dom}

Beyond finite alphabets the rank condition of Section~\ref{limits}
has two counterparts, one for optimal designs and one for designs
close to optimality. Throughout this section we assume that $E$ is
standard Borel and that $\cP$ is convex, satisfies the line condition
and is dominated by a single probability measure.

\subsection{A common statistic for one observation}
Choose a sequence $(P_i)$ dense in the model in total variation
and containing dense sequences in both endpoint families. Arrange
that $P_1$ and $P_2$ are supported on opposite sides of $A$.
Such a sequence exists by separability of $L^1$ for a probability
measure on a standard Borel space. For $a_i>0$ with
$\sum_i a_i=1$, set
\[
 \lambda=\sum_i a_iP_i,\qquad f_i=dP_i/d\lambda,\qquad
 S(y)=(f_i(y))_{i\ge1}.
\]
Choose density versions taking values in $[0,1/a_i]$. Every model
law is dominated by $\lambda$ and has a density measurable in $S$.
Indeed, approximate the law in total variation by members of the
sequence, then pass from $L^1$ convergence of their densities to
almost sure convergence along a subsequence.

The mark is also measurable in $S$ outside a common null set.
Consider the union of the positivity sets of the event-side endpoint
densities in the sequence. This union lies in $A$ up to a null set
and, by density, has full mass under every event-side law. The line
condition therefore makes the difference null under every model law.
Since each density depends only on the statistic, the regular
conditional law of $Y$ given $S$ under $\lambda$ serves for all
model laws. Write $\lambda_S$ for the law of $S$ under $\lambda$
and define $P_S$ analogously.

Average the stopping indicator over the seed and the product of the
conditional laws, then over permutations. Denote the resulting weight
on tuples of statistic values by $b_l^S$. The experiment with strata
$b_l^S P_S^{\otimes l}$ is equivalent to $D$. For the reverse kernel,
weight the joint law of a uniform permutation, the corresponding
conditional draws and the seed by the stopping indicator, then divide
by $b_l^S$ as in Lemma~\ref{shuffle}. This construction needs no
conditional law of the seed. Likewise, $D_*$ is equivalent to its
version on tuples of statistic values.

\begin{prop}\label{minimal}
At any budget the exact decomposition formula is
\[
 1-t_{\dec}(D)=
 \min_{l\in I}\frac{\ess_{\lambda_S^{\otimes l}} b_l^S}{\omega_l}.
\]
\end{prop}
\begin{proof}
Thinning attains the stated fraction. To prove necessity we first
extend the input experiment and the identity for the successful
output to the total variation closure of $\cP$. The finite-product
bound makes each truncated cost continuous, so the mean budget
extends by monotone convergence. The first $N$ observations and the
seed give a total variation bound of $N\|P-Q\|_{\tv}$ for the record
when we replace all paths longer than $N$ by a common symbol.
Each omitted mass is at most
$B/(N+1)$, which proves continuity of the full input law.
The forward kernel defines the extended output on both branches.
Contraction in total variation extends the reverse identity as well.
By convexity the closure contains $\lambda$.

Fix a decomposition with positive success probability.
Compare $\lambda$ with
$(1-\sum_{i=1}^k t_i)\lambda+\sum_{i=1}^k t_iP_i$ for each $k\ge2$
and all positive rational $t_i$ summing to less than one. By the
equality argument in Theorem~\ref{fixed}, the input and successful
output tuples yield identical products of the factors
\[
            1+\sum_{i=1}^k t_i(f_i(y)-1)
\]
outside a single null set, since the comparisons are countable.
By density these products agree as polynomials in $t$. The first two
laws are supported on opposite sides, so almost surely at least one of their
densities vanishes at each entry. Every factor is thus nonconstant.
Unique factorization and the common constant term one give equal
lengths and equal multisets of the first $k$ coordinates of $S$.

For a fixed tuple length the sets of permutations matching the first
$k$ coordinates are finite, nested and nonempty. Hence one permutation
matches every coordinate. After uniform reshuffling, the input law
on tuples of statistic values therefore dominates the successful
output measure. Thus $b_l^S\ge s\omega_l$ almost everywhere under
$\lambda_S^{\otimes l}$.
\end{proof}

\subsection{Noninteger budgets above one}
For a bounded measurable real function $h$ on the statistic space,
write $N(h)=\sup_{P\in\cP}|\E_P h(S)|$. A task admits a \emph{linear
guarantee} if there is a finite $C$ such that every design admits
a simulation with failure probability at most $C\ep_D$. The family
is boundedly complete if $N(h)=0$ implies $h=0$ $\lambda_S$-almost
everywhere.

\begin{theorem}\label{character}
Let $B>1$ be noninteger.
\begin{enumerate}
\item Every optimal design admits extraction with probability one
if and only if the statistic family is boundedly complete. In that
case every optimal design is equivalent to $D_*$.
\item A linear guarantee for extraction, a linear guarantee for
decomposition and the following uniform bound are equivalent.
\begin{equation}\label{norming}
 \|h\|_{L^\infty(\lambda_S)}\le K N(h)
 \quad\text{for every bounded measurable }h
\end{equation}
for some finite $K$ independent of the function.
\end{enumerate}
\end{theorem}

\begin{proof}
For sufficiency, polarize $b_l^S-\omega_l$ over the convex model
at each occupied length. The mixed integrals are bounded in absolute
value by $A_l e_D$. Integrate over all but one coordinate and apply
\eqref{norming} to the resulting function. This permits replacement
of the remaining marginal by any normalized restriction of $\lambda_S$,
at a cost of at most a factor $K$. Repeat in each coordinate and
apply the rectangle argument. We obtain the almost everywhere bound
$K^l A_l e_D$ and hence a decomposition by Proposition~\ref{minimal}.
When $e_D=0$, bounded completeness alone permits the successive
replacements with zero error.

For necessity in part 1, suppose every optimal design admits
extraction with probability one. Given $N(h)=0$, take $r$ draws and
continue for one more with probability $w+\delta h(S(Y_1))$.
Either sign of a sufficiently small $\delta$ gives the optimal
length law. For any pair $P,Q$ with densities $f,g$ relative to
$\lambda$ and affinity $b=\int\sqrt{fg}\dd\lambda$, the difference
in affinity between $D$ and $D_*$ is
\[
      \delta b^{r-1}(b-1)\int h(S)\sqrt{fg}\dd\lambda .
\]
This is the product calculation of Theorem~\ref{rank}. A kernel
cannot decrease affinity, by conditional Cauchy--Schwarz applied to
the two input densities under the joint law induced by their average.
Considering both signs forces the integral to vanish for $0<b<1$.
It also vanishes at $b=0$ or $1$ by disjointness or $N(h)=0$,
respectively. The identity extends to the closure because convergence
of densities in $L^1$ implies convergence of their square roots
in $L^2$.

Take $f=1$ and $g=1+t(g_0-1)$, where $g_0$ is a finite convex
combination of the $f_i$. Since $g_0$ is bounded, the square root
admits a uniform expansion near zero. Every coefficient in its Taylor
series is nonzero, so $\int h(S)(g_0-1)^k\dd\lambda=0$ for every $k\ge0$.
Homogeneity and comparison of coefficients give the same identity
for all mixed products of the $f_i-1$. Polynomial approximation on
compact boxes in finitely many coordinates, followed by a monotone
class argument on cylinder sets, gives $h=0$ $\lambda_S$-almost
everywhere. This proves part 1.

Now assume that extraction admits a linear guarantee with constant
$C$. By part 1 the statistic family is boundedly complete. Each
endpoint family inherits this property on its own side. Indeed, extend
a function of mean zero on that side by zero on the other, then apply
the line condition. For arbitrary $h$, set $a_0=\sup_P\E_P h(S)$
and continue from $r$ to $m$ with probability
\[
           q(S(Y_1))=w+\delta(h(S(Y_1))-a_0)
\]
for sufficiently small $\delta>0$. The choice of the centering
constant ensures feasibility. Using $T^0$ gives $\ep_D\le 2\delta N(h)$.
Indeed, conditional on the first observation, the expected difference
in loss between fixed lengths $m$ and $r$ depends only on the first
mark and has absolute value at most one. For either mark of positive
probability the line condition bounds the conditional expectation of
$h(S)-a_0$ in absolute value by $2N(h)$.

Let $s\ge1-C\ep_D$ be the guaranteed success probability. Fix either
side and consider success with all $m$ output marks on that side.
By Section~\ref{necessity}, on any line through a corresponding
endpoint this outcome cannot arise from an input of length $r$.
Average the indicator of a length-$m$ input followed by this outcome
over the conditional draws, seed and kernel, then symmetrize the
resulting function of $m$ statistic values. Its product mean under
every endpoint law on that side is $sw$. By convexity, polarization
and the zero-error coordinate argument, the function equals $sw$
almost surely under every such product law.

Yet the function is bounded above by $m^{-1}\sum_i q(S_i)$. If
$q<sw$ on a set of positive probability under an endpoint law, all
$m$ entries could fall in that set with positive probability, a
contradiction. Thus $q\ge sw$ on both sides, $\lambda_S$-almost
everywhere. Consequently $h\ge a_0-w(1-s)/\delta\ge-(1+2wC)N(h)$.
Applying the same argument to $-h$ proves \eqref{norming}.
\end{proof}

\subsection{Integer and subunit budgets}
At the remaining budgets a different question arises. Are there
sets of positive measure whose probabilities are uniformly small
over the whole model, to any prescribed tolerance? Put
\[
 \tau=\inf_{H:\lambda_S(H)>0}\sup_{P\in\cP}P_S(H).
\]

\begin{theorem}\label{rare}
Suppose $B$ is a positive integer or $0<B<1$. Decomposition admits
a linear guarantee if and only if $\tau>0$. If $\tau=0$, designs
can have arbitrarily small positive excess and zero reversible
fraction. For $B\le1$ extraction always admits a linear guarantee.
\end{theorem}
\begin{proof}
If $\tau>0$, applying the definition to upper level sets approaching
the essential supremum gives \eqref{norming} for nonnegative functions
with $K=1/\tau$. Here $u=\omega_m-b_m^S\ge0$ almost everywhere.
Indeed, at an integer budget $\omega_m=1$, while for $B<1$ the
decision to take the first draw precedes the data and has probability
at most $B$. For any $m$ admissible laws, expand the $m$-fold product
of their average and retain the terms using each index once.
Nonnegativity, symmetry and convexity bound the mixed integral of
$u$ by $m^m e_D/m!$. The successive coordinate argument gives
$u\le m^m e_D/(m!\tau^m)$ almost everywhere. The stratum of
length zero, when present, has no deficit. Proposition~\ref{minimal}
now gives the desired bound.

If $\tau=0$, choose sets $H$ of positive $\lambda_S$-mass with
$q=\sup_P P_S(H)$ arbitrarily small. For integer $m\ge2$, stop at
$m-1$ if the first statistic lies in $H$ and at $m$ otherwise.
Estimate by $1/2$ on early stopping and by $T^0_m$ otherwise.
Coupling with the reference bounds the extra risk by $q/4$, yet
$b_m^S=0$ on $H^m$.

For $0<B\le1$, take a first observation with probability
$a_0=B/(1+q)$ and a second precisely when the first statistic lies
in $H$. The expected cost is at most $B$. Ignore the second
observation and couple the decision to take the first with the
reference decision using the same uniform random variable. The
risk increase is at most $B-a_0\le Bq$, yet $b_1^S=0$ on $H$.

In both cases the length characterization gives strictly positive
excess and Proposition~\ref{minimal} gives zero reversible fraction.
For extraction when $B\le1$, the construction in Section~\ref{one}
uses the first draw and thins the empty records. The line condition
alone suffices for the resulting bound.
\end{proof}

\begin{example}[Different guarantees at every integer $m\ge2$]\label{strict}
Observe a pair $(Z,H)$ consisting of a Bernoulli mark and a
nonnegative integer $H$. Given either mark, allow any mixture of
the two laws
\[
 u_0=v_1=1/2,\quad u_1=v_0=0,\quad
 u_j=2^{-j},\quad v_j=6\cdot4^{-j}\quad(j\ge2).
\]
Allow all mark probabilities and vary the two conditional mixtures
independently. The model is the convex hull of four endpoint laws.
For a fixed mark no two pairs $(u_j,v_j)$ are proportional, so $S$
distinguishes all points. The largest probability attainable at a
point tends to zero along the tail, whence $\tau=0$.

Extraction nevertheless admits a linear guarantee. Let $P_*$
assign equal weights to the four endpoints. For $y=(z,j)$,
\[
 P(y)=2u_jP(z,0)+2v_jP(z,1).
\]
Each coefficient is at most $8P_*(y)$. For an $m$-tuple $y$,
expand $P^{\otimes m}(y)$ in the probabilities of tuples $a$ whose
entries are drawn from the four points with second coordinate zero
or one. The coefficient $c_a(y)$ is nonnegative and bounded by
$8^mP_*^{\otimes m}(y)$.

For the symmetrized length-$m$ density $b=b_m$, put
$e=\sup_P\PP_P(L\ne m)$. For $s=1-2\cdot8^m e>0$, keep density
$\min(b(y),s)$ at $y$. To supply the deficit $(s-b(y))_+$, allocate
$c_a(y)(s-b(y))_+$ units of input density from each $a$.
Each $a$ has $P_*^{\otimes m}$-mass $8^{-m}$, so $1-b(a)\le8^m e$
and $b(a)-s\ge8^m e$. This surplus covers its total additional
allocation, which is at most $8^m\int(1-b)\dd P_*^{\otimes m}\le8^m e$.
Dividing by the available density gives a common kernel, and the
expansion gives exactly $sP^{\otimes m}$ on success. If $s\le0$,
declare failure on every input. Theorem~\ref{integer} gives the
linear bound.
\end{example}

\section{Conclusions and open problems}\label{conclude}

The inspector in Section~\ref{intro} is evaluated on the failure rate
alone. In a full model, a bound on the excess risk for that one
quantity also controls the probability of recovering a reference
sample of breaking strengths. The strength of the guarantee depends
on what the second investigator must preserve. At budget one, the
sharp coefficient doubles if the original experiment must be
recoverable in turn. For extraction, the detail recorded by the
instrument can affect the sharp coefficient as soon as the budget
exceeds two. The optimal distribution of the sample size follows
from the line condition alone.

Three questions concern the sharp constants. At a fixed noninteger
budget above three, what are the unrestricted coefficients even for
binary observations? At budget three, four cells on one side suffice
to attain the upper bound in \eqref{fullupper}. How many are necessary
when the other side consists of one cell? Finally, how large an
alphabet suffices to approximate the extraction coefficient in a
general density model to a prescribed relative precision? The
finite-horizon estimate controls how long the record must be.
It leaves open how many distinct values each observation must take.

\appendix
\section{A sharp polynomial inequality for the tilted beta law}\label{poly}

\begin{lemma}\label{polybound}
Let $c>0$ and $\xi=\Be(1+c/2,1+c/2)$. Every real polynomial $f$ of
degree at most $n$ that is nonnegative on $[0,1]$ satisfies
\[
 \max_{[0,1]} f\le \M_n\int f\dd\xi ,
\]
where $\M_n$ is given by \eqref{nik}. For each $n$ some nonzero
polynomial attains equality.
\end{lemma}

\begin{proof}
We first bound squares of polynomials, then show how the zeros of
an extremizer reduce the general case to weighted squares.

Under $x=2p-1$ the image $\zeta$ of $\xi$ has density proportional
to $(1-x^2)^{c/2}$ on $[-1,1]$. We continue to write $f$ for the
transformed polynomial. For each $j$ let $Q_j$ be the orthogonal
polynomial of degree $j$ normalized by $Q_j(1)=1$. Indeed, an
endpoint zero would allow division by the corresponding linear
factor, yielding a polynomial of lower degree with nonzero inner
product with $Q_j$. Symmetry gives parity.

Set $\lambda_j=j(j+c+1)$. We claim that
\begin{equation}\label{ode}
 (1-x^2)Q_j''-(c+2)xQ_j'=-\lambda_jQ_j
\end{equation}
holds. Indeed, integration by parts shows that the operator on the
left is symmetric on polynomials, since the weight $(1-x^2)^{1+c/2}$ in divergence form
vanishes at both endpoints. It preserves every space of polynomials
of bounded degree. Orthogonality and comparison of leading
coefficients now give \eqref{ode}. For $j\ge1$ put
\[
 F_j=Q_j^2+(1-x^2)(Q_j')^2/\lambda_j.
\]
Differentiation gives $F'_j=2(c+1)x(Q'_j)^2/\lambda_j$.
Since $F_j(\pm1)=1$, we have $F_j\le1$ throughout the interval.
In particular $|Q_j|\le1$, a bound that also holds for $Q_0=1$.

Write $d_j=1/\int Q_j^2\dd\zeta$. Orthogonality, parity and
evaluation at one give the three-term recurrence
$xQ_j=A'_jQ_{j+1}+(1-A'_j)Q_{j-1}$, with $Q_{-1}=0$.
Differentiate at one using $Q'_j(1)=\lambda_j/(c+2)$, then equate
the inner product of $xQ_j$ with $Q_{j+1}$ to that of $Q_j$ with
$xQ_{j+1}$. We obtain
\[
 A'_j=\frac{j+c+1}{2j+c+1},\qquad
 \frac{d_{j+1}}{d_j}=\frac{A'_j}{1-A'_{j+1}},\qquad
 d_j=\frac{2j+c+1}{c+1}\frac{(c+1)_j}{j!},
\]
starting at $d_0=1$. Thus for $\deg u\le k$,
\begin{equation}\label{squares}
 |u(x)|^2\le J'_k\int (u)^2\dd\zeta,\qquad
 J'_k=\sum_{j=0}^k d_j=
 \left(1+\frac{2k}{c+2}\right)\frac{(c+2)_k}{k!}.
\end{equation}
Cauchy--Schwarz in the orthogonal expansion gives the inequality,
and successive differences verify the sum. At $x=1$ equality
holds for $u=\sum_{j=0}^k d_jQ_j$.

We now locate the zeros of an extremizer. The nonnegative
polynomials of degree at most $n$ with integral one form a compact
set, since the integral of the absolute value is a norm on this
finite-dimensional space. Fix an evaluation point. Among all
polynomials maximizing the value there, choose one maximizing
$\int f^2\dd\zeta$. Factor it as $gq$, collecting in $g$ all roots
in the closed interval with their multiplicities. Choose signs so
that $g\ge0$ and $q>0$ there. If $\deg g<n$, set
$b=\int xg\dd\zeta/\int g\dd\zeta$. Both perturbations
$gq\pm\delta g(x)(x-b)$ are feasible for sufficiently small positive
$\delta$. Since their average maximizes evaluation, each does too.
But the mean of their squared norms exceeds $\int f^2\dd\zeta$ by
$\delta^2\int g(x)^2(x-b)^2\dd\zeta(x)>0$, a contradiction.
Thus all $n$ roots lie in the interval, and nonnegativity forces
each interior root to have even multiplicity.

For $n=2k$ the two endpoint multiplicities have the same parity.
The extremizer is therefore a square as in \eqref{squares} or has
the form $(1-x^2)b_0^2$ with $\deg b_0\le k-1$. In the latter case
$Q'_1,\ldots,Q'_k$ form an orthogonal basis for this degree range
under $(1-x^2)\dd\zeta$, with squared norms $\lambda_j/d_j$ by
\eqref{ode} and integration by parts. Applying $F_j\le1$ and
Cauchy--Schwarz gives
\[
 (1-x^2)b_0(x)^2\le\left(\sum_{j=1}^k d_j\right)
                    \int(1-y^2)b_0(y)^2\dd\zeta(y).
\]
Thus a square attains the global maximum, also when $k=0$.

For $n=2k+1$ the endpoint multiplicities have opposite parity.
By reflection it suffices to consider $(1+x)(u)^2$. Put
$R_j=(Q_j+Q_{j+1})/(1+x)$. Parity makes the numerator vanish at
the left endpoint, so the quotient is a polynomial of degree $j$.
Under $(1+x)\dd\zeta$ it is orthogonal to all lower degrees. The
three-term recurrence gives its leading coefficient relative to
$Q_j$ as $1/A'_j$, whence
\[
 \int(1+x)R_j^2\dd\zeta=\int R_j(Q_j+Q_{j+1})\dd\zeta=1/(A'_jd_j).
\]
To bound this new basis, we use the following identity for $j\ge1$.
\begin{equation}\label{rise}
 Q_{j+1}=xQ_j-\frac{1-x^2}{j+c+1}Q'_j .
\end{equation}
Indeed, test the right-hand side against a polynomial with
$\deg v\le j-1$. Integration by parts pairs $Q_j$ with
$xv+\{(1-x^2)v'-(c+2)xv\}/(j+c+1)$. The term of degree $j$
cancels. Parity gives orthogonality to $Q_j$, and the value at
the right endpoint is one. This proves \eqref{rise}. Now write
$\sqrt{1+x}R_j=\sqrt{1+x}Q_j-
\sqrt{1-x}\sqrt{1-x^2}Q'_j/(j+c+1)$.
Cauchy--Schwarz and continuity at the endpoints give
\[
 (1+x)R_j(x)^2\le
 \left(1+x+(1-x)\frac{j}{j+c+1}\right)F_j(x)\le2.
\]
The same bound holds for $R_0=1$. Expanding in the $R_j$ basis
and applying Cauchy--Schwarz bounds the ratio of the maximum to
the integral by
\[
 2\sum_{j=0}^k A'_j d_j=2\sum_{j=0}^k\frac{(c+2)_j}{j!}
    =\frac{2(c+3)_k}{k!}.
\]
At the right endpoint $u=\sum_{j=0}^k A'_jd_jR_j$ attains equality.
\end{proof}

The constant is sharp on the cone of nonnegative polynomials. The
argument does not require an extremizer to occur as the deficit of
a sequential design.
At integer budgets Theorem~\ref{integer} gives the same coefficient
as the general bound for $m=1,2$ and a smaller one for $m\ge3$.
Indeed, for $r\ge2$ the polynomial $p^{r-2}[p-t(1-p)]^2$ is nonnegative
and equals one at $p=1$. Its integral is strictly less than $M_r$
for small $t>0$, since the derivative of the integral at zero is
$-2\int p^{r-1}(1-p)\dd\xi<0$. Thus $\M_r>1/M_r$.

\section{Linear programs with controlled relative error}\label{lpsec}
For $B>2$ we consider both recovery coefficients on the full simplex
of laws on a fixed finite alphabet with both marks. The alphabet
reduction in Theorem~\ref{alphabet} extends the decomposition result
to every full model.

The horizon reduction in Theorem~\ref{finiteh} still leaves a
continuous decision space and polynomial inequalities on a simplex.
We give a convergent sequence of bounds that uses only finitely
many linear inequalities at each step. The relative error can be
prescribed in advance, even though the ratio defining the coefficient
includes designs of arbitrarily small positive excess.

\subsection{Data for the linear programs}
Fix $B>2$, a finite alphabet with both marks and an integer $T>m$.
The type $a$ of a word records the multiplicities of its letters.
Put $n=|a|$, $N_a=n!/\prod_i a_i!$ and $q^a=\prod_i q_i^{a_i}$,
where $q$ is a probability vector and $p$ is its total mass on the
event side. Write $\omega_n$ for the reference masses, with zero
mass outside the occupied lengths $\mathcal I=I$.

For each prefix $y$ write $h_y$ for the unconditional mass of seeds
that stop at that prefix. These masses are nonnegative and sum to
one along every path of length $T$. Set
$b_a=N_a^{-1}\sum_{y:\,a(y)=a}h_y$. For either task there is a
finite nonempty list of nonnegative vectors $\gamma$ with
$\gamma_0=0$ such that the minimum failure probability is
\begin{equation}\label{cuts}
 1-\min_\gamma\sum_a\gamma_a b_a .
\end{equation}
For decomposition use one vector per occupied type, with weight
$1/\omega_{|a|}$ at that type and zero elsewhere. For extraction
use the linear program of Section~\ref{truncate}. Allocate masses
$x_{ab}\ge0$ from each input type $a$ to occupied output types
$b\le a$ coordinatewise, subject to
\[
 \sum_b x_{ab}\le N_a b_a,\qquad
 \sum_a x_{ab} q^a=s\omega_{|b|}N_b q^b .
\]
Homogenize to degree $T$ and equate coefficients. For normalized
input the largest feasible $s\ge0$ is automatically at most one.
Eliminate the allocation variables by pairing lower and upper
bounds. Every right-hand side is a nonnegative linear combination
of row capacities. Since $s=0$ is feasible, only the upper bounds
on $s$ matter, giving \eqref{cuts}. The empty input cannot supply
any occupied type. This elimination requires no nondegeneracy
assumption on a dual basis.

For each vector set $\Delta=\sum_a\gamma_a\omega_{|a|}-1\ge0$.
Nonnegativity follows because the reference recovers itself.
The construction will distinguish the cases $\Delta=0$ and
$\Delta>0$. We use $K_n$ for all $n\ge0$, with $K_0=2H_B$.
For $n\ge1$ put
\[
 A_n=\frac1{n!}\sum_{i=1}^n\binom ni i^n,\quad A_0=1,\qquad
 K_n=2H_B A_n ,
\]
where $H_B=D_+\mathcal N_r$ with
$\mathcal N_{2j}=(1+2j/(c+2))(c+2)_j/j!$ and
$\mathcal N_{2j+1}=2(c+3)_j/j!$.
Set $d=T+2$ and let $M$ be the square Gram matrix of order $(d+1)$
with entries $M_{ij}=\int p^{i+j}\dd\Pi$ indexed from zero. Put
$J_d=1+\sum_{ij}|(M^{-1})_{ij}|$. For integers $N\ge d$ and $L\ge1$
define
\[
 \eta_F=\frac{d(d-1)A_d J_d}{N},\qquad
 \eta_G=\frac{T(T-1)A_T H_B}{N}.
\]

\subsection{One linear problem per vector}
Let $s$ now denote a nonnegative scale, unrelated to the success
probability. Use nonnegative prefix variables $a_y'$ summing to
$s$ along every path, with type averages
$u_a=N_a^{-1}\sum_{y:\,a(y)=a}a_y'$. Impose the linear constraints
\[
 |u_a-s\omega_{|a|}|\le K_{|a|},\qquad
 0\le O=s-\sum_a\gamma_a u_a .
\]
Maximize $O$. Let $z_a$ denote the posterior mean under $\Pi$
after a word of this type, namely $(\#\text{ones}+c/2)/(|a|+c)$.
Introduce a real variable $l_a$ for the scaled first moment of the
deviation from $z_a$ and a variable $v_a\ge0$ for the scaled squared
deviation. When $\Delta=0$ and $|a|\in\mathcal I$, leave $l_a$
unrestricted and set $v_a=0$. At every other type impose the
following tangent bounds.
\begin{equation}\label{tangent}
 -z_a u_a\le l_a\le (1-z_a)u_a,\qquad
 v_a\ge2b l_a-b^2 u_a\quad
 (b=i/L,\ i=-L,\ldots,L).
\end{equation}
The linear program uses two polynomials, one for the relaxed excess
risk and one for the unused budget, both at the chosen scale.
\begin{align*}
 F(q)&=\sum_a N_a q^a
   \{u_a(z_a-p)^2+2l_a(z_a-p)+v_a\}-sV_B,\\
 G(q)&=sB-\sum_a |a|N_a q^a u_a.
\end{align*}
Homogenize both polynomials to degree $N$ using powers of
$\sum_i q_i$, then divide each coefficient by the corresponding
multinomial coefficient. Require every resulting coefficient of $F$
to be at most $1+\eta_F$ and every such coefficient of $G$ to be at
least $-\eta_G$. These constraints are linear.

Let $U$ be the largest optimum among these linear programs and put
\begin{align}
 K_*&=\max\left(\sum_{n=0}^T K_n,\
   \max_{\gamma:\Delta>0}\frac{\sum_a\gamma_a K_{|a|}}{\Delta}\right),\nonumber\\
 \zeta&=\eta_F+\eta_G/(4B)+K_* /(4L^2),\label{errorLP}
\end{align}
omitting an empty maximum.
\begin{theorem}[Finite linear bounds]\label{linear}
On the specified alphabet the horizon-$T$ coefficient satisfies
\[
 \frac{U}{1+\zeta}\le C_{j,T}\le U .
\]
For the unrestricted coefficient the lower bound still holds.
The upper bound becomes $(1+\beta_T)U$, where we may take
$\beta_T=H_B/(4\lfloor(T+1-m)^2/4\rfloor)$.
\end{theorem}

\begin{proof}
We first bound the error introduced by testing Bernstein coefficients.
Suppose a polynomial of degree at most $h$ is bounded in absolute
value by $K$ on the simplex. Polarization bounds its degree-$h$
Bernstein coefficients in absolute value by $A_h K$. Indeed,
evaluate its symmetric multilinear form on a list of $h$ vertices,
allowing repetitions. In the inclusion--exclusion expansion, a
subset of size $i$ contributes at most $i^h K/h!$ in absolute value.

At degree $N\ge h$ the coefficient at type $a$ is the mean of the
degree-$h$ entries obtained by drawing $h$ objects without replacement
from the $N$ objects of that type. This follows by multiplying by
$(\sum_i q_i)^{N-h}$. The polynomial value at $a/N$ is the corresponding
mean with replacement. Couple the draws until the first repeated
object. The union bound on pairs of draws then bounds the difference
of the means by $A_h K h(h-1)/N$.

For the upper bound consider a design of positive excess and take
$s=1/\ep_D$ and $a_y'=s h_y$. Averaging within types and compactness
of the finite product of decision intervals give a minimax estimate
common to all words of each type. Start with the true scaled first
and second moments. Lemma~\ref{length} gives
$|\PP_q(L=n)-\omega_n|\le2H_B\ep_D$ even outside the occupied lengths.
Indeed, at a noninteger budget the total mass outside them is at
most $\E(r-L)_++\E(L-m)_+$, and at an integer budget it is the missing
reference mass. Polarization gives the required bounds on $u_a$.
Moreover, $0\le G\le H_B$ since the unused budget is bounded by the
truncation deficit at $m$.

For the true polynomial $F$ we have $F\le1$. On each binary line
$1-F$ is nonnegative and has $\Pi$-integral at most one by the Bayes
bound. Its vector of power coefficients is $M^{-1}$ times its vector
of moments of orders $0,\ldots,d$, all of which lie in $[0,1]$.
Since the lines cover the simplex, $|F|\le J_d$ everywhere.
Apply the Bernstein estimate to both polynomials. When $\Delta=0$,
omitting the squared deviations at occupied lengths can only decrease
the Bernstein coefficients, as each omitted term is a nonnegative
multiple of a monomial. The vector maximizing the failure probability
yields $O=t_j(D)/\ep_D$. This proves the upper bound.

For the lower bound start with a feasible point satisfying $O>0$.
At each type subject to \eqref{tangent}, use the estimate
$z_a+l_a/u_a$ if $u_a>0$ and any estimate otherwise. At zero mass
the first moment vanishes. Taking the grid point nearest to $l_a/u_a$
at positive mass shows that the true squared deviation costs at most
$v_a$ plus $u_a/(4L^2)$.

For $\Delta>0$, the objective and the type bounds imply
$s\Delta\le\sum_a\gamma_a K_{|a|}$. The scaled masses at any $q$ sum
to $s$. For $\Delta=0$, the types subject to \eqref{tangent} have
total scaled mass at most $\sum_n K_n$ since their reference weights
vanish. Thus the additional cost is uniformly bounded by $K_* /(4L^2)$.

When $\Delta=0$, add $D'$ units of the reference design, increasing
$s$ by $D'$ and each occupied $u_a$ by $D'\omega_{|a|}$. This leaves
$O$, $G$ and the expression for $F$ unchanged. Indeed, the chosen
vector is tight at the reference, which uses the full budget and
under the estimates $z_a$ has constant risk $V_B$.
Keep $l_a$ fixed. Since all $z_a$ are interior, for sufficiently
large $D'$ the adjusted estimates $z_a+l_a/u_a$ are admissible.
Their omitted scaled square costs $l_a^2/u_a$ tend uniformly to zero
over the finite set of occupied types. This dilution allows a tangent
grid of fixed spacing even as excess risk tends to zero.

Finally add $\eta_G/B$ units of the design that stops immediately
and estimates by $1/2$. This restores feasibility of the budget
because a polynomial lies between its extreme Bernstein coefficients.
The numerator cannot decrease, since $\gamma_0=0$. The extra scaled
excess is at most $\eta_G/(4B)$. Divide all masses by the new path
total and realize the prefix probabilities by successive subintervals
of a uniform seed.

The resulting failure probability is at least $O$ divided by the
new total, while the excess is at most $(1+\zeta+o(1))$ divided
by that same total. Exact recovery at zero excess implies that the
excess is positive. Letting the amount of dilution tend to infinity
when needed gives the lower bound and also proves finiteness of the
linear optima. The horizon comparison follows from Theorem~\ref{finiteh}.
\end{proof}

\subsection{An exact series and its limits}
For each $i\ge1$ choose $T$ so that $\beta_T\le 2^{-i-2}$. At this
$T$ choose $N,L$ so that $\zeta\le2^{-i-2}$ using \eqref{errorLP}.
For a fixed finite alphabet denote the resulting lower endpoint by
$a_i$. For decomposition in a full model take the maximum of the
lower endpoints over the feasible alphabet pairs of total size at
most $m+1$ with both sides represented, as in Theorem~\ref{alphabet}.
Put $l_i=\max_{j\le i}a_j$. Then
\[
 C=l_1+\sum_{i\ge1}(l_{i+1}-l_i),\qquad
 0\le C-l_i\le 2^{-i}l_i .
\]
Indeed, the product of the two relative factors is at most $1+2^{-i}$.
Given the calibrated constants and the feasible alphabet sizes, each
term requires only finitely many arithmetic operations and comparisons.
For instance, one may eliminate variables by pairing bounds and
retaining the objective until the last step. The number of variables,
types and elevated coefficients may make the calculation impractical.

For extraction in a density model, enumerate the feasible alphabet
pairs in order of total size. At stage $i$, compute the stage-$i$
lower bound for each of the first $i$ pairs, or for all pairs if
the list is shorter, and retain the running maximum. Each fixed pair
is revisited at arbitrarily high precision. By Theorems~\ref{alphabet}
and~\ref{finiteh}, the limit is the desired supremum. The relative
error bound applies to the maximum over the pairs considered at that
stage. It gives no guarantee for the omitted pairs.

\clearpage

\section*{Verification and reproducibility}
Three proofs use finite calculations in exact arithmetic. The
supplementary files \texttt{certificate.py}, \texttt{rich\_cert.py}
and \texttt{separation.py} implement, respectively, the six-point
comparison in Section~\ref{cert}, the word inequalities in
Lemma~\ref{threepure} and the finite range of the comparison in
Section~\ref{separate}. The proofs specify the rational expressions,
ranges and tests. All decimal examples are illustrative.

The formal development uses Lean~4.19.0 and mathlib v4.19.0. The statement
index follows the numbering of this paper and identifies the
declarations for each theorem, proposition, lemma, example and
numbered remark. Some statements combine several declarations.
The index also records results used outside the numbered statements.
The formal proofs concern the mathematical assertions encoded in
Lean. The correspondence between the manuscript and those assertions
is a separate part of the review.

The results on statistical risk and recovery are collected in
\texttt{PaperMain.theorem\_two\_three} and
\texttt{Paper01.risk\_and\_recovery}. For the sharp coefficients,
the choice of random seed is part of the supremum. A fixed Lean
universe for the seeds allows arbitrary measurable types in that
universe, including continuous randomization. For the finite-alphabet
problem the development proves invariance under a change of seed
universe. A pathwise horizon constraint gives the same set of
risk and failure ratios as the corresponding almost-sure constraint
under each law.

The proof of Theorem~\ref{allsep} covers noninteger as well as
integer budgets. The formal argument for the larger degrees uses
a direct bound on the Bernstein coefficients. Theorems~\ref{binary}
and~\ref{rich} are proved in \texttt{Paper01.theorem\_12\_1} and
\texttt{Paper01.theorem\_12\_2}. In particular, the formal proof of
Lemma~\ref{endpointlemma} can use tangent bounds and a degree-$14$
Bernstein calculation in place of the degree-$54$ calculation in
the text. The proof of Lemma~\ref{threepure} bounds the remaining
continuation charges after a finite sum.

The accompanying development also proves the alphabet reduction,
the projection step for polynomial sign conditions over the reals,
algebraicity of the finite-horizon coefficients for algebraic $B$,
and the bounds and series of Appendix~\ref{lpsec}.
In Section~\ref{dom}, a single statistic is constructed before
the budget is chosen.

The three Python programs described above remain available as
reproducible calculations for the printed arguments. Their outputs
are not premises of the Lean proofs. The verification archive
contains the source, a declaration index and build instructions.
It includes a check of the axioms used by the theorem declarations,
allowing only propositional extensionality, choice and quotient
soundness.

\section*{Use of artificial intelligence}
The author made extensive use of AI assistants from OpenAI to
develop mathematical arguments, search the literature, draft and
revise the manuscript, implement formal proofs and perform
computational checks. Automated checks cover only the statements
encoded in the corresponding files. They do not establish priority
or constitute independent peer review.

\end{document}